\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{longtable}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Planar Sets with Few Distinct Distances Have Number-Field Structure, Rich Lines and Sharp Line Covers}, pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Oc}{\mathcal O}

\title[Planar sets with few distinct distances]{Planar Sets with Few Distinct Distances Have Number-Field Structure, Rich Lines and Sharp Line Covers}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25383257}{December 18, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/DAEYL.XFKGA}{mathpreprints.org/DAEYL.XFKGA}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Erd\H{o}s showed in 1946 that $n$ points of the square grid determine $O(n/\sqrt{\log n})$ distinct distances, and conjectured
that no set of $n$ points in the plane does better by more than a constant factor; this was recently proved by Price. Erd\H{o}s asked in 1986 whether the optimal sets have lattice
structure, contain of order $\sqrt n$ points on a line, and can be covered by few lines, and Sheffer posed the first two questions for
all near-optimal sets. We answer the second and third questions, and the first up to a small exceptional set that cannot be removed, with number-field structure in place of lattice structure.
Fix $C\ge1$ and let $P$ be a set of $n$ points determining at most $Cn/\sqrt{\log n}$ distances, with $n$ large.
For every fixed $\varepsilon>0$ and $n$ large in terms of $C$ and $\varepsilon$, after a similarity all but $\varepsilon n$ points of $P$ lie in a box of algebraic integers of a single nonreal number field $K$
from a finite list depending on $C$, with all conjugates $O_{C,\varepsilon}(n^{1/[K:\mathbb Q]})$, and some line contains at least $c(C)\sqrt n$ points of $P$. Moreover $P$ is covered by
$O_C(\sqrt n)$ parallel lines in each of two directions, and every real algebraic curve of degree $k$ contains $O_C(k\sqrt n)$ points
of $P$, which answers a question of Sheffer without the $\varepsilon$ loss. Thus the largest number of collinear points and the least
number of lines covering $P$ are both of order $\sqrt n$. In these normalized coordinates every point of $P$ lies in
the field of a positive proportion of the set, and the product of its denominator and height is at most
$(\log n)^{\log 2-1/2+o(1)}$; this exponent is sharp. Conversely, every bounded
arithmetic box determines $O(n/\sqrt{\log n})$ distances; for example, a bounded window of $\mathbb Z[\zeta_5]$ is near-optimal
although every translate of a planar lattice contains only $O(\sqrt n)$ of its points.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.5}{6.3}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_few-distinct-distances-rich-lines/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-18, 13:05 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25383257}{doi:10.5281/zenodo.25383257} (latest \href{https://doi.org/10.5281/zenodo.25383256}{25383256}) $\cdot$ \href{https://github.com/david44hello/paper_few-distinct-distances-rich-lines/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04101}{Hexagon 2612.04101}
\item \textbf{2026-12-18, 14:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25385698}{doi:10.5281/zenodo.25385698} $\cdot$ \href{https://github.com/david44hello/paper_few-distinct-distances-rich-lines/tree/v2}{GitHub v2}
\item \textbf{2026-12-18, 15:28 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25388274}{doi:10.5281/zenodo.25388274} $\cdot$ \href{https://github.com/david44hello/paper_few-distinct-distances-rich-lines/tree/v3}{GitHub v3}
\item \textbf{2026-12-20, 14:08 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25452177}{doi:10.5281/zenodo.25452177} $\cdot$ \href{https://github.com/david44hello/paper_few-distinct-distances-rich-lines/tree/v4}{GitHub v4}
\item \textbf{2026-12-23, 11:45 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25564138}{doi:10.5281/zenodo.25564138} $\cdot$ \href{https://github.com/david44hello/paper_few-distinct-distances-rich-lines/tree/v5}{GitHub v5}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_few-distinct-distances-rich-lines/tree/v4/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 19 of 27 checked statements are proved unconditionally (finiteness and box normalization in~Lemma~4.8, parallel-line and point-count bounds in~Lemma~4.9, collinear distance lower bounds and single-field rich-line extraction in~Theorem~4.10, the finite field capture step of~Theorem~5.2, box counting and unit balancing in~Lemmas~5.3 and~5.4, the cardinality bounds of~Theorem~7.1, the field, rotation, subspace, rank-two subgroup, line, and lattice-cover bounds of~Example~7.5, and the line bound of~Remark~7.6), and 8 (the bounded-box deduction of~Proposition~4.7, the three implication forms of~Theorem~4.10, the field-capture implication of~Theorem~5.2, the line-covering and curve-intersection deductions of Corollary~5.7 and~Theorem~5.8, and the almost-all-points deduction of~Remark~6.2) are proved from unformalized results proved in the paper's own text: Propositions~3.9 and~4.5 for~Proposition~4.7 and Theorem~4.10, Proposition~4.7 and~Theorem~4.10 part~1 for the remaining~Theorem~4.10 and~Theorem~5.2 implications, and the coordinate-projection bounds of~Theorem~5.6 together with the denominator-height bounds of~Theorem~5.2 for~Corollary~5.7, Theorem~5.8, and~Remark~6.2, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Propositions~3.4, 3.8, 3.9, 4.5, 4.7, and~7.4, Lemmas~3.1--3.3, 3.5--3.7, 4.1--4.4, 7.2, and~7.3, Theorems~4.10, 5.2 height bound, 5.5, 5.6, 6.1, and~7.1 distance bound, Corollary~5.7, Theorem~5.8, and~Examples~7.5 distance bound and~7.7 are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}
Our contributions:
\begin{itemize}
\item \textbf{Rich lines.} A planar set with $O(n/\sqrt{\log n})$ distinct distances has a line with $\Omega(\sqrt n)$ of its points
  (Erd\H{o}s 1986; previously even $\Omega(n^{\varepsilon})$ was open, Sheffer's Problem~3). Theorem~\ref{thm:A}.
\item \textbf{Arithmetic structure.} Such a set is, up to $\varepsilon n$ points and a similarity, a large subset of a bounded box
  of algebraic integers in a nonreal number field from a finite list (Erd\H{o}s's lattice-structure question of 1986;
  Sheffer's Problem~2). Theorems~\ref{thm:A} and~\ref{thm:C}.
\item \textbf{Every point.} All points lie in that field, and the product of denominator and height is at most
  $(\log n)^{\log 2-1/2+o(1)}$, with a sharp exponent. Theorems~\ref{thm:B-points} and~\ref{thm:sharp-product}, Example~\ref{ex:outlier}.
\item \textbf{Line covers and curves.} $P$ is covered by $O_C(\sqrt n)$ parallel lines in each of two directions (Erd\H{o}s's
  line-cover question of 1986), and a curve of degree $k$ holds $O_C(k\sqrt n)$ points (Sheffer's Problem~4 without the $\varepsilon$).
  So both the largest collinear subset and the smallest line cover have size $\Theta_C(\sqrt n)$. Theorems~\ref{thm:projections},
  \ref{thm:B-curves} and Corollary~\ref{cor:B-cover}.
\item \textbf{Converse and a new extremal family.} Bounded arithmetic boxes have $O(n/\sqrt{\log n})$ distances, so the
  characterization is sharp up to the exceptional set; near-optimal sets need not be close to any lattice (Example~\ref{ex:zeta5}),
  and the exceptional points can be far away with large denominators (Example~\ref{ex:outlier}). Theorem~\ref{thm:converse}.
\end{itemize}

\subsection*{Background}
For a finite set $P\subset\mathbb R^2$ let $D(P)$ be the number of distinct positive distances it determines. Erd\H{o}s~\cite{erdos46}
introduced the problem and observed that a $\sqrt n\times\sqrt n$ section of $\mathbb Z^2$ has $D=O(n/\sqrt{\log n})$, by the
Landau--Ramanujan theorem; he later called the statement that this order is minimal ``an old and probably very difficult conjecture
of mine''~\cite[p.~147]{erdos86}. Guth and Katz~\cite{gk} proved $D(P)\gg n/\log n$, and Price~\cite{price} recently proved
$D(P)\gg n/\sqrt{\log n}$, settling Erd\H{o}s Problem~\#89. Following Sheffer's survey~\cite{sheffer}, call $P$ \emph{near-optimal} if
$D(P)=O(n/\sqrt{\log n})$. Erd\H{o}s~\cite{erdos86} asked whether the optimal sets ``have lattice structure'', whether they contain of
order $\sqrt n$ points on a line, and, as ``a stronger result'', whether $c\sqrt n$ (or $n^{1-\varepsilon}$) lines contain all
the points~\cite[p.~148]{erdos86}. Sheffer posed the first two questions
for near-optimal sets \cite[Problems~2 and~3]{sheffer}, the second also in the weak form $\Omega(n^{\varepsilon})$; Sheffer writes that ``even this weaker variant remains
open''. The best known lower bound was a line with $\Omega(\sqrt{\log n})$ points, due to Szemer\'edi, as stated in~\cite[p.~2]{szz}
and~\cite[p.~1]{rrs}; \cite[\S2]{sheffer} states it as $\Omega(\log n)$. In the other direction, Sheffer, Zahl and de Zeeuw~\cite{szz} proved
that a line contains $O(n^{7/8})$ points of a near-optimal set, later improved to $O(n^{43/52}(\log n)^{-21/52})$ by Raz, Roche-Newton
and Sharir~\cite[Theorem~1 and the remark after it]{rrs}; see~\cite[\S2]{sheffer} for this history. Sheffer, Zahl and de Zeeuw conjectured that no line contains
$\Omega(n^{1/2+\varepsilon})$ points of a near-optimal set~\cite[Conjecture~1.2]{szz}, and Sheffer asked whether every constant-degree curve
contains $O(n^{1/2+\varepsilon})$ points \cite[Problem~4]{sheffer}. Sheffer also suggested that ``perhaps the near-optimal sets are exactly the ones that could be obtained from the sets
$L_r$''~\cite[\S2]{sheffer}, where $L_r=\{(i,j\sqrt r):i,j\in\mathbb Z,\ 1\le i,j\le\sqrt n\}$.

Theorems~\ref{thm:A}, \ref{thm:B-points}, \ref{thm:projections}, \ref{thm:B-curves}, \ref{thm:C} and~\ref{thm:converse} and
Corollary~\ref{cor:B-cover} answer Problems~3 and~4 and give a structural answer to Problem~2 up to $\varepsilon n$ exceptional
points, which cannot be removed (Example~\ref{ex:outlier}): up to $\varepsilon n$
points a near-optimal set is a large subset of a bounded box of algebraic integers in a nonreal number field, it has a line with
$\Omega(\sqrt n)$ points, it is covered by $O_C(\sqrt n)$ lines, and every curve of degree $k$ holds $O_C(k\sqrt n)$ of its points. In particular Conjecture~1.2 of~\cite{szz} holds in the strong form $O_C(\sqrt n)$. The exponent $1/2$ is sharp for the
square grid. Sheffer's suggestion is too narrow: Example~\ref{ex:zeta5} is a near-optimal window of $\mathbb Z[\zeta_5]$ that meets
every translate of a planar lattice in $O(\sqrt n)$ points.

\subsection*{Method}
Price proves his theorem by contradiction. Assuming $D(P)\sqrt L/n\to0$, he places a positive proportion of $P$ in a ``box'' (a
bounded region of a lattice of a number field, Definition~1.2 of~\cite{price}), improves the box repeatedly at a summable cost in
points, and reaches a contradiction with a sieve lower bound for $D$. We run the same machine at a \emph{fixed} constant: under
$D(P)\le Cn/\sqrt L$ every step survives with constants depending on $C$, and the improvement can be iterated down to a box of
parameter bounded in terms of $C$ (Part~I is Section~\ref{sec:fixedAB}, Part~II is Section~\ref{sec:fixedCD}). A bounded box is, after normalization, a box of algebraic integers of embedding size
$O(n^{1/d})$, and pigeonhole over the lines of two rational directions gives the rich lines. For the remaining points we use a new
bisector argument: a point $z$ sees $\gg n\sqrt L$ equidistant pairs of the structured core, each pair forces $z$ onto a
perpendicular bisector defined over $K$, and counting admissible bisector directions at the finite and infinite places of the real
subfield bounds the product of the denominator and the height of $z$ by $O(\sqrt L)$ (Part~III, Sections~\ref{sec:every-point}--\ref{sec:converse}). For the sharp covers we take many
points of large denominator or height with distinct coordinates, and at each split prime we sieve the core by the less populated of the
two conjugate residue classes. A second-moment argument then finds one such point from which the surviving core points have distances
of bounded multiplicity, and the number of survivors exceeds the distance bound.

\section{Notation, Price's boxes, and the fixed-constant hypothesis}\label{sec:notation}
Throughout, $C\ge1$ is fixed, $P\subset\mathbb C$ with $|P|=n$, $L=\log(2n)$, $W=\log L$, and
\begin{equation}\label{eq:ab-distance}
  \mathbf H(C):\qquad D(P)\le Cn/\sqrt L .
\end{equation}
A \emph{box of parameter $T$ and degree $d$} is as in Price~\cite[Definition~1.2]{price}.

\section{From a fixed distance bound to the first arithmetic box}
\label{sec:fixedAB}

Recall \(\mathbf H(C)\) and the conventions of \S\ref{sec:notation}.
A bound stated with \(\log n\) implies \eqref{eq:ab-distance}
after increasing \(C\) by at most a factor \(\sqrt{2}\).
The comparison and arithmetic arguments in this section are those of
Price~\cite{price}. We give the quantitative extensions we need.
In particular, the small-\(o\) hypothesis in his Assertion B would exclude
the very examples of interest here. We do not apply that assertion.

We use the section and equation numbering of \cite{price}
when discussing Price's arguments.
Within a cited argument we use its local symbols. The fixed coefficient in
\eqref{eq:ab-distance} will be denoted by \(C_*\) when \(C\) has another
local meaning. Implied constants can depend on \(C_*\), and lower thresholds
can increase with it. The powers of the scale parameters in the conclusions
will be unchanged. When taking subsets we keep the reference size \(n\)
until explicitly relabeling. If we relabel a set of size \(n'\ge\alpha n\),
then
\[
   D(P')\,\frac{\sqrt{\log(2n')}}{n'}\le C_*/\alpha .
\]
In particular a fixed number of relabelings with total loss \(o(n)\)
requires at most \(2C_*\) for large \(n\).

\subsection{Length counts, probability and the coordinate field}

A segment is an ordered pair of distinct points, and a comparison is an
ordered pair of segments of the same length. Its direct motion \(g\) takes
the source endpoints in order to the target endpoints. Its multiplier
is the quotient of target by source displacement. The multiplicity \(k_g\)
counts all point matches. The incidence bounds in \cite[\S\S2.1, 2.3--2.4,
2.6]{price}, in particular (2.1), (2.2) and (2.6), are independent of
\eqref{eq:ab-distance}.

\begin{lemma}[Comparison estimates]\label{lem:ab-comparison}
For any set \(\mathcal S\) of \(b n^2\) segments, \eqref{eq:ab-distance}
implies the lower bound
\[
  \#\{\text{comparisons in }\mathcal S\times\mathcal S\}
       \ge b^2 n^3\sqrt L/C_* .
\]
If \(N\) comparisons are forbidden, then in each nonempty length
class one can choose a reference such that at most
\(\sqrt{D(P)N}\) segments in total have a forbidden comparison
to their reference. Under the law \(\Pi_0\) of \cite[\S2.2]{price}
an event of \(N\) comparisons has probability at most
\(2\sqrt{C_* N/(n^3\sqrt L)}\).
\end{lemma}

\begin{proof}
For class sizes \(m_\ell\), the count is \(\sum m_\ell^2\), giving the
first estimate by Cauchy--Schwarz. If \(N_\ell\) comparisons in a class
are forbidden, choose the target of least forbidden indegree.
Its indegree is at most \(N_\ell/m_\ell\le\sqrt{N_\ell}\).
Sum and apply Cauchy--Schwarz. For the last assertion, \(\Pi_0\) chooses
a uniform segment and then a uniform segment of its length. With
\(m=n(n-1)\) and now using all segments,
\(\sum\Pi_0^2=D(P)/m^2\) by \S2.2. Cauchy--Schwarz and
\(m\ge n^2/2\) give the claim. Each segment marginal is uniform, and
the probability of both segments lying in a fraction \(\rho\) of all
segments is at least \(\rho^2\) by conditioning on the length.
Moreover conditioning \(\Pi_0\) on an event of probability at least
\(1/2\) contained in the middle range of \cite[(2.4)]{price} gives
\[
   \sum\Pi^2 \le \frac{16 C_*}{n^3\sqrt L}
              \le \frac{e^{2W}}{n^3 L}
\]
for large \(n\). This verifies (2.4) with its entropy parameter \(2W\),
so the estimates (2.5) still apply.
\end{proof}

\begin{lemma}[Field generation]\label{lem:ab-field}
Suppose \(0,1\in P\) and \eqref{eq:ab-distance} holds.
For sufficiently large \(n\), \(F=\mathbb Q(P)\) is nonreal,
stable under conjugation and generated by the multipliers with
\(k_g\ge\exp(L^{0.2})\). For distinct embeddings of \(F\) into
\(\mathbb C\), after removing \(O_{C_*}(n^2L^{-0.1})\) segments,
at most \(n^3L^{0.1}\) comparisons between remaining segments have
multipliers on which those embeddings agree.
\end{lemma}

\begin{proof}
We give the argument of \cite[Lemma 2.1 and the paragraph following it]{price}.
For a proper conjugation-stable subfield \(E\subset F\),
an affine \(E\)-line \(a+bE\), \(b\ne0\), contains at most \(2D(P)\) points.
Indeed, otherwise send this line to \(E\) by similarity. For any point
outside \(E\), three points in \(E\) are at equal distance from it.
They cannot be collinear. Subtracting the three squared-distance equations
in pairs gives an invertible linear system for the point and its conjugate
over \(E\). Thus all points lie on the original affine \(E\)-line, which
contains \(0,1\) and therefore equals \(E\), a contradiction.
The incidence estimate in \cite[\S2.5]{price} gives
\(O(n^2/j^3+n/j)\) affine \(E\)-lines containing at least \(j\ge2\)
points. Dyadic summation to the cap \(2D(P)\) gives
\(O(n^2/J+nD(P))=O_{C_*}(n^2 L^{-0.1})\) segments on lines
with more than \(J=L^{0.1}\) points. For each remaining source there
are at most \(nJ\) remaining targets of the same \(E\)-direction.

Take \(E\) generated by the indicated rich multipliers. They belong to
\(F\) and conjugation inverts them. If \(E\) is proper the preceding
count bounds the comparisons with these multipliers by \(n^3J\).
The others cost \(O(n^3 L^{0.2})\) by \cite[(2.1)]{price}. This contradicts
Lemma~\ref{lem:ab-comparison} on the remaining \((1-o(1))n^2\)
segments. Hence \(E=F\), and \(F\) cannot be real since a collinear set
determines at least \(n-1\) distances. For the last claim take instead
the field generated by all unit-modulus elements on which the embeddings
agree. This field is proper since it lies in the equalizer of two distinct
embeddings. It is stable under conjugation since each generator \(u\)
satisfies \(\overline u=u^{-1}\). Thus the same count applies without
any multiplicity restriction.
\end{proof}

\subsection{Affine coordinates and the degree bound}

For use in both this subsection and the spatial argument, the extraction
in \cite[\S5.3, (5.6)--(5.7)]{price} has the following input under
\eqref{eq:ab-distance}. Keep its hypotheses on grids and admissibility.
If \(a_0n^2\) segments are omitted and at most \(N\) comparisons among
the rest are inadmissible, the fraction violating (5.6) is
\begin{equation}\label{eq:ab-extract}
   O\left(a_0+\sqrt{C_*(1+N/n^3)/\sqrt L}\right).
\end{equation}
Indeed all internal comparisons of the remaining violators are among
those \(N\) or the \(O(n^3)\) admissible exceptions in \S5.3.
Apply Lemma~\ref{lem:ab-comparison}. Alternatively, suppose \(p\)
bounds the total \(\Pi_0\)-probability of inadmissible comparisons
on \(P'\), including those involving omitted segments.
The same argument using both-segment probability then gives
\(O((p+O_{C_*}(L^{-1/4}))^{1/2})\). The diagonal adds only \(1/n\).
This supplies the extraction estimates of \S5.3. The population and
difference-set conclusion (5.7) uses only these exceptional fractions.
We use the deterministic estimates in \cite[\S\S5.1,
5.2, 5.4]{price} with their original hypotheses.

\begin{lemma}[Affine estimates with fixed coefficient]\label{lem:ab-affine}
In \cite[Lemma 6.1 and Proposition 7.1]{price}, replace the distance
hypotheses by \eqref{eq:ab-distance}. Both
conclusions hold, including the bound (6.2) for \(W^3\le H\le L^{0.01}\),
the simultaneous normalization (7.1) for at most \(W^{10}\) embeddings,
and the endpoint and motion exception probability \(O_{C_*}(L^{-0.01})\).
\end{lemma}

\begin{proof}
For the single affine coordinate satisfying (6.1), the chain partition in
\cite[\S6.1]{price} costs \(O(n^3W)\) comparisons by (2.6).
The exceptional oriented segments therefore number
\(O_{C_*}(n^2L^{-1/4}\sqrt W)\) by Lemma~\ref{lem:ab-comparison}.
The maximal deleted subtrees cost \(n^2L^{-10}\) more pairs.
For regular segments the dyadic multiplier ranges of \S6.1
have polynomial cardinality in \(L\). At each level the middle-range
cost of violating mass comparability is \(O(n^3)\) by (5.5) and the
singleton estimate of \S6.2. The two ends cost
\(O(n^3 L^{0.15})\) by (2.1). Consequently the violating fraction is
\[
 O_{C_*}\big(L^{-1/4}\sqrt W+L^{(0.15-0.5)/2}\big)=O_{C_*}(L^{-0.15}).
\]
The identical bound from \eqref{eq:ab-extract} applies to the popular
sum test at the chosen level. These are separate estimates at each level,
so no factor counting all levels is needed. This supplies (6.3);
the grid growth and slope argument of \S\S6.2--6.3 uses only this
grid, its population bounds and the comparison upper estimates, giving
(6.2).

In \cite[\S6.4]{price}, a disk and its enlarged exterior each containing
at least \(nL^{-0.07}\) points give at least
\(n^3L^{0.22}/C_*\) comparisons between the crossing segments.
The ratio partition there costs \(O(n^3)\) in the middle,
and adding the ends still costs only \(O(n^3 L^{0.15})\).
This proves the radius restriction. In the last disk test
of \S6.4, failure would cover all slopes comparing
\(\gg n^2\) long segments by at most \(e^{5H}\) disks of the radius
in (6.2). Their middle cost is at most \(n^3e^{-95H}\), and the ends
again cost \(O(n^3L^{0.15})\), contradicting the lower bound
\(\gg_{C_*} n^3\sqrt L\). The point losses, including \(O(nL^{-0.07})\)
for the radius restriction, fit \(O_{C_*}(nL^{-0.06})\).

For simultaneous coordinates take the intersection in \S7.1.
For \(r\le W^{10}\) the initial loss is \(O_{C_*}(rnL^{-0.06})\)
points and there are \(O(rn^2e^{-W^3})\) irregular segments.
The omission of the ends and \(W^{O(1)}\) further tests each costing
\(O(n^3)\) uses \(O(n^3 L^{0.16})\) comparisons. By
\eqref{eq:ab-extract} the grid loss in \S7.1 is at most
\(O_{C_*}(n(re^{-W^3}+L^{-0.17}))\), within the stated
\(O(n L^{-0.15})\) allowance. For the last hypothesis of the row
argument in \S7.2, \(n^2 L^{-0.03}\)
segments still have \(\gg_{C_*} n^3 L^{0.44}\) comparisons after
discarding irregular segments and before the \(O(n^3L^{0.16})\)
omissions. Thus more than \(n^3\) remain. This gives (7.6) and the
maximum determinant normalization in \S7.3.

There are two further comparisons in the induction adding an embedding.
In the zero-width test on \(Y^2\) in \S7.4 there remain
\(\gg n^2L^{-0.06}\) segments after irregular and subfield-line
exclusions by Lemma~\ref{lem:ab-field}. The cost of matching on \(Y\)
is \(O(n^3Le^{-h})\), \(h=W^{100}\), and the coincident multipliers
cost \(O(rn^3L^{0.1})\) by that lemma. Together with previous omissions
these are \(o(n^3 L^{0.38})\). The lower bound is
\(\gg_{C_*} n^3 L^{0.38}\). In the large-coordinate test on
\(A\times Y\) there the same lower bound holds and the
ratio partition costs only \(O(n^3)\) beyond the matching test and
previous omissions. Hence both contradictions persist. The deterministic
induction of \S7.4 now loses at most
\(W^{O(1)}nL^{-0.03}\) further points. The probability cost of
\(O(n^3 L^{0.16})\) comparisons is \(O_{C_*}(L^{-0.17})\).
Adding the point and irregular-segment losses by uniform marginals gives
the required \(O_{C_*}(L^{-0.01})\).
\end{proof}

\begin{proposition}[Fixed-coefficient Assertion A]\label{prop:fixedA}
For all sufficiently large \(n\) satisfying \eqref{eq:ab-distance},
a direct similarity puts \(P\) in a nonreal conjugation-stable number
field of degree at most \(100W^2\).
\end{proposition}

\begin{proof}
Normalize two points to \(0,1\) and take \(F=\mathbb Q(P)\).
Lemma~\ref{lem:ab-field} supplies the involution. Suppose there are
more than \(100W^2\) embeddings. In the orbit selection of
\cite[\S8.1]{price}, the probability loss in
Lemma~\ref{lem:ab-affine} is \(o(\eta)\) for \(\eta=L^{-0.006}\).
The two strict tests in any separated orbit therefore still have
witnesses. The additional losses for \(m=\lceil W^2\rceil\) orbits of
a nearly compact or nearly real type are \(O(m\eta)\).
By (6.2) and Lemma~\ref{lem:ab-comparison}, two prescribed slope
disks at parameter \(W^{450}\) have negligible comparison probability.
This verifies the last witness test. The real block construction of
\S\S8.2--8.3 gives (8.2), with \(r=m\) or \(2m\) blocks.

By the probability form of \eqref{eq:ab-extract}, the fraction of
points lost in \S8.4 is
\[
  O_{C_*}((L^{-0.01}+m\eta+L^{-1/4})^{1/2})
       =O_{C_*}(L^{-0.0025}).
\]
The extra
\(O(n^3Le^{-h})\) exclusions have smaller probability.
For the projected size test, a fraction at least \(L^{-0.001}\) of
segments has internal probability at least \(L^{-0.002}\).
Subtracting \(O_{C_*}(L^{-0.0025})\) exceeds the probability of
any \(n^3\) comparisons for large \(n\), verifying the test of \S8.4.
For the contraction selection in \S8.5, the retained count
is \(\gg_{C_*} n^3\sqrt L\). The largest of at most \(e^{30m H_0}\)
bins thus exceeds the \(O(mn^3e^{-100m H_0})\) forbidden cost.
These inputs give the grid estimate (8.8) by \S\S8.5--8.6.

Condition on the retained comparisons. Lemma~\ref{lem:ab-comparison}
permits the parameter \(2W\) in (2.4). The entropy error per endpoint
in \S8.7 is \(o(1)\) since \(O_{C_*}(L^{-0.0025})\) times the log
label count \(O(L^{0.0015})\) tends to zero, as does the binary entropy
of the error. The mutual information costs \(O(W)\) by (2.5).
Thus the scale selection of \S8.7 applies, with
\(2W+\log(L^{0.08})=o(r)\). The distance-independent entropy
obstruction \cite[Proposition 4.1, using Proposition 3.1 and
Lemma 3.2]{price} gives the contradiction. A finitely generated
extension of \(\mathbb Q\) of positive transcendence degree has
infinitely many complex embeddings, by varying a transcendence basis.
The bound on embeddings therefore proves the proposition.
\end{proof}

\subsection{Spread and the difference set}

\begin{lemma}[Spatial spread]\label{lem:ab-spread}
In \cite[Proposition 10.1 and Lemma 10.2]{price}, the conclusion
(10.1), the exclusion (10.4), and the reference estimate in \S10.9
hold with the distance bound \(C_* n/\sqrt L\) throughout.
In particular, after a similarity and the removal of
\(O_{C_*}(n/W^4)\) points the remaining points lie in the unit disk and
each disk of radius \(n^{-1/2}\le r\le 1\) contains at most
\(n F_0 r^{1.35}\) of them, where \(F_0=\exp(W^{6100})\).
\end{lemma}

\begin{proof}
The two-orientation estimates in \cite[\S9, Lemma 9.1 and
Proposition 9.2]{price} and the grid implication (10.2) in \S10.1
do not assume a bound on \(D(P)\).
For the initial scales in \S10.2 use Lemma~\ref{lem:ab-affine}
on the physical coordinate. The two ends of the multiplicity range cost
\(O(n^3L^{0.15})\), hence the point loss per grid by
\eqref{eq:ab-extract} and (5.7) is \(O_{C_*}(nL^{-0.175})\),
within \(O(nL^{-0.15})\). Internal comparisons number
\(\gg_{C_*} n^3\sqrt L\), since the set has size \((1-o(1))n\).
Subtracting the ends and \(O(n^3Le^{-W^{100}})\) for the two motion
tests preserves this order. Thus (6.2) excludes concentration about
\(1,-1\) and separates two rotations in the chosen arc as in
\S10.2. In particular the mass bound (10.3) follows, the
\(O(W)\) grids together with the initial restriction costing
\(O_{C_*}(nL^{-0.05})\) points.

For (10.4) keep \(n\) as the reference size even when the working set
has size \(n/W^5\). The mean square bound (10.5) and the exclusions
in \S10.4 use the spatial and cell bounds of (10.4), independently of
its distance inequality. The line cap for every further subset is
\(1+C_*n/\sqrt L\), by distances from a terminal point on the line.
Thus at the cutoff \(J=L^{0.10}\) the dyadic count of
lines with \(\ge j\) points used in \S10.5 costs at most
\[
  O\big(n^2/J+n(1+C_*n/\sqrt L)\big)=O_{C_*}(n^2L^{-0.10})
\]
segments. With these segments removed, the two-order eligibility
test (10.7) costs \(O(n^3L^{0.10})\) comparisons by \S10.4 and (9.7).
Any segment family whose internal comparisons all fail, even with
another \(O(n^3)\) exclusions, therefore has size at most
\[
   O\big((D(P)n^3L^{0.10})^{1/2}\big)=O_{C_*}(n^2L^{-0.20}).
\]
In \S10.5 the extra cost for mismatched cells is
\(O(n^3 L^{-24})+o(n^3)\). The argument also applies to
the long pairs failing both popularity tests in \S10.6,
where the cost is \(O(n^3)\). Restoring the rich-line exception
gives \(O_{C_*}(n^2 L^{-0.10})\) in each case. This is
\(o((n/(10W^5))^2)\), and the median deletion costs
\(O_{C_*}(n W^5 L^{-0.10})=o(n/W^5)\).

The representative-energy and piece extraction in \S\S10.6--10.8
use these bounds on each union of whole cells of size
\(\ge n/(10W^5)\). They do not sum exceptional sets over extractions.
The union of the pieces in \S10.8 has \(\gg n/W^5\) points,
so even after the rich-line deletion it has \(\gg n^2/W^{10}\)
segments. These yield \(\gg_{C_*}n^3\sqrt L/W^{20}\) comparisons,
which dominates both the \(O(n^3L^{0.10})\) eligibility losses
and the \(O(n^3 W^{200000})\) bound for the small number of arcs
in \S10.8. This gives the two separated motions required
there. Then (10.2) forces
\(\log |X|\ge(2-o(1))\log R\) against the upper bound
\((1.42+o(1))\log R\) there, proving the exclusion.
Consequently at each refinement in \S10.9 fewer than
\(n/W^5\) points lie in the cells to be removed, proving (10.1)
over the \(O(W)\) refinements. Finally the reference choice
in \S10.9 applies to the \(O(n^3L^{0.1})\) exclusions
by Lemma~\ref{lem:ab-comparison}, with at most
\(O_{C_*}(n^2L^{-0.2})\) further exceptional segments.
\end{proof}

\begin{lemma}[Unrestricted residue estimates]\label{lem:ab-residues}
Under \eqref{eq:ab-distance} the unrestricted regimes in
\cite[\S\S13 and 15]{price} give the conclusions of Propositions
13.1, 15.1 and 16.1 there, with their other hypotheses unchanged.
If \(P\) lies in a conjugation-stable number field of degree at
most \(100W^2\), then for each fixed \(0<\theta<1/4\) there is a
subset \(V\) of size \((1-o(1))n\) with
\[
                            |V-V|\le n\exp(L^\theta).
\]
\end{lemma}

\begin{proof}
For \(S=L,\ H=L^{0.005}\), the hypothesis in
\cite[\S11.1]{price} holds even for arbitrary
segment sets of area at least \(L^{-0.02}\), where area means
cardinality divided by \(n^2\). Indeed Lemma~\ref{lem:ab-comparison}
gives at least \(n^3L^{0.46}/C_*>n^3L^{0.40}\) comparisons.
This verifies the unrestricted alternative in \S13. The local
estimates of Propositions 11.1 and 12.1, and the deletion tests in
Proposition 13.1, use only this comparison hypothesis. Lemma 14.1
is independent of the distance count.

For Proposition 15.1 intersect the resulting set with the spread set
of Lemma~\ref{lem:ab-spread}, using the similarity only for the
incidence estimates. The only additional lower count is in the stopping
test of \S15.4. If the first rule removed
\(n L^{-0.02}\) or more points, their internal nonzero segments
remaining after \(O_{C_*}(n^2 L^{-0.1})\) rich-line exclusions
would number \(\gg n^2 L^{-0.04}\). Thus they have
\(\gg_{C_*}n^3 L^{0.42}\) comparisons. The tested range in either
orientation contributes \(O(n^3 L S^{-30})\) by (15.8), the high
tail \(O(n^3\log S)\) by (15.3), and the low range in both
orientations \(O(n^3 L^{0.1})\) by \S10.9 as proved above.
The contradiction prevents the stop. The suffix and moment estimates
then use (15.8) on the completed intervals.
In the order allocation argument of Proposition 16.1 the exclusions
in \S16.1 cost \(O(n^3 L^{0.1})\) comparisons per group.
The reference choice above costs \(O_{C_*}(n^2L^{-0.2})\) segments
per group, even after the preceding restrictions. There are only
\(O(W)\) groups. In particular this loss is
\(O_{C_*}(n^2L^{-0.19})\), and the conclusion with some positive
power saving follows from the unchanged order lists in \S16.1.
Proposition 17.1 uses the local comparison hypothesis, already verified.

We finish the fixed-coefficient form of \cite[Proposition 18.1]{price}.
In \S18.1 the oriented witnesses of area \(\rho\) cost
\(O_A(n^3 W)\) comparisons by (2.6), with \(A\) the fixed
prime threshold exponent. Hence
\(\rho^2\sqrt L\ll_A C_* W\), so the simultaneous order and
archimedean level lists lose \(O_{A,C_*}(n^2 L^{-1/4}\sqrt W)\)
segments. Fix \(0<\gamma<\theta/4\). Apply the order bound of
Proposition 16.1 with \(\gamma\) and then Proposition 17.1 as
in \S18.2. The degree bound gives \(d\le L^{\gamma/10}\)
eventually and the at most \(d\) applications of the latter have
combined loss \(o(n^2)\). The finite orders give at most
\(\exp(2L^\gamma)\) choices of principal ideal per squared length.
The embedding bins and bounded-unit count in \S18.2
contribute at most \(\exp(O_A(dW+d^2))\) more as a factor.
Since \(D(P)\le n\) for large \(n\), the displacement set \(M\)
on the surviving segments in both orders has size
\(\le n\exp(3L^\gamma)\). As only \(o(n^2)\) segments were deleted,
all but \(o(n)\) vertices of the surviving set \(U\) miss at most
\(|U|/4\) neighbors. Each difference of these good vertices has
at least \(|U|/2\) distinct representations in \(M-M\) via common
neighbors. The asserted bound follows from
\(2|M|^2/|U|\le n\exp(L^\theta)\).
\end{proof}

\subsection{Compressing heights and constructing a box}

\begin{lemma}[Height compression]\label{lem:ab-heights}
Under \eqref{eq:ab-distance} and the field conclusion of
Proposition~\ref{prop:fixedA}, the conclusions of
\cite[Proposition 21.1 and \S21.5]{price} hold for each sufficiently
small fixed \(\rho>0\). In particular, after a similarity and passage
to \((1-o(1))n\) points, relabeling their size and logarithm by \(n,L\),
the points are integral in their normalized difference field \(K\),
with
\[
 \max_{z\in P,\sigma}\log^+|\sigma z|\le\exp(L^\rho),
 \qquad \kappa=\max(1,\log(|P-P|/n))\le L^\rho .
\]
They admit the proper progression and cover of (21.1) in that paper.
\end{lemma}

\begin{proof}
Use \(0<\xi<\min(0.01,\rho/10)\), \(\epsilon=\xi/10000\),
and apply Lemma~\ref{lem:ab-residues} with \(\theta<\epsilon/100\).
After relabeling, \(\kappa\le L^{\epsilon/50}\) and
\(d\le200 W^2\). The proper progression estimate
\cite[(5.3) and \S21.4]{price} gives the preliminary
cover (21.3), since its rank, log size excess and log covering
number are \(O(\kappa^6\log(2+\kappa))\) and doubling the widths
costs at most the rank times \(\log 2\) in log size.

In the preliminary assertion of \cite[\S21.2]{price}
allow any fixed distance coefficient. The short-relation and
moving-factor estimates, Lemmas 19.1 and 20.1 there, and the
content test of \S21.1 require no distance hypothesis.
Applied to (21.3), the segment exclusions of \S\S21.2--21.3
remove \(o(n^2)\) segments and give the multiplier list (21.6)
for the remaining bad segments. In every comparison of two of them,
at least one orientation uses this list of size \(\exp(O(L^{2\tau}))\)
with \(0<3\tau<1/2\) as chosen in \S19.
For each listed multiplier and orientation the sum of match
multiplicities over translations is \(n^2\). Thus those with
\(k_g<n\exp(-L^{3\tau})\) cost at most
\(n^3\exp(O(L^{2\tau})-L^{3\tau})=o(n^3)\) in all.
For larger multiplicities sum (2.1) over the entire range in
each orientation, at cost \(O(n^3(1+L^{3\tau}))\). Consequently
the number \(B_0\) of remaining bad segments satisfies
\[
   (B_0/n^2)^2\ll C_* L^{-1/2}(1+L^{3\tau})=o(1).
\]
This is the smallness needed in \S21.3. Restoring the
\(o(n^2)\) exclusions leaves a base point with \((1-o(1))n\)
good partners. The common clearing of long coefficients and
residual offsets there therefore gives the
preliminary log-height bound \(\exp(L^\xi)\).

Translate one of these integral points to zero. For a nonzero
integral difference \(\alpha\), multiply by
\(|N_{K_{\rm old}/\mathbb Q}(\alpha)|/\alpha\).
The multiplier is integral and
the new points lie in the field generated by the difference ratios
to \(\alpha\). This field is stable under conjugation by
Lemma~\ref{lem:ab-field} applied to the retained points normalized
by \(\alpha\). The degree has not increased, and the norm formula
bounds the log sizes by \(O((d+2)(1+\exp(L^\xi)))\). Subset
restriction before the similarity can increase \(\kappa\) by at
most \(o(1)\). Thus a fresh application of (5.3) gives (21.1),
including \(r+|\log(|B|/n)|+\log(2|A|)\le L^\rho\) for the
progression \(B\) and offsets \(A\).

Finally let \(R=L^a,\ 0<a<0.01,\ \rho<a/100\).
The largest width has \(\log M_1\ge L^{1-2\rho}\) by the size and
rank bounds. Freeze all widths below \(e^{R^{0.4}}\) and the
offsets. The resulting cover has at most
\(\exp(O(L^\rho(1+R^{0.4})))\) cosets of \(\beta_1 K_1\),
where \(K_1\) is generated by the wide coefficient ratios to
\(\beta_1\). The square of this number is less than
\(\exp(L^{0.2})\). Two matches of every motion reaching the latter
threshold therefore have the same pair of source and target cosets.
Their differences show that the multiplier lies in \(K_1\).
Lemma~\ref{lem:ab-field} gives \(K_1=K\), as required.
\end{proof}

\begin{proposition}[Rotation model with fixed coefficient]\label{prop:fixed22}
Assume the hypotheses of \cite[Proposition 22.1]{price},
replacing the distance bound in \S22.1 by \eqref{eq:ab-distance}.
In particular (22.1)--(22.3) hold, \(R\to\infty\),
\(R\le L^{0.01}\), \(d=R^{o(1)}\), \(\omega\sqrt L\ge R^{0.4}\),
and at least \(c_{\rm ret}\omega n^2\) nonzero passing segments
are retained in at most \(D(P) R^{0.04}\) colors refining length,
where \(c_{\rm ret}>0\) is fixed.
A direct similarity puts \(\gg n\) points into a box
of parameter \(R^{20}\) in a conjugation-stable subfield of \(K\),
with the original \(n\) in the volume bound.
If the first range of (22.2) also has the lower bound \(c_0 ab\),
\(c_0>0\) fixed, and at most \(O(\omega n^2 R^{-0.04})\)
passing pairs are unretained, the loss is \(O(nR^{-0.03})\).
For fixed counting constants the additional threshold on \(R\) is
at most \((A_1 C_*)^{15}\) for a sufficiently large \(A_1\)
depending on those constants, including \(c_{\rm ret}\).
\end{proposition}

\begin{proof}
Use the rotation, module and two-witness estimates of
\cite[\S\S22.2--22.6]{price}.
We spell out the interface with the color count.
The rotations of small height and the insignificant motions in
\S22.2 cost \(O(\omega n^3 R^{0.21})\) comparisons by
the passing upper bounds in (22.2). The exceptional pairs of
rotation and displacement in \S22.5 cost \(o(\omega n^3 R^{-100})\)
comparisons by the partition and (22.2) in \S22.6.
These bounds and the exceptions allowed in (22.3) do not require
the number of colors. With \(\mathcal E\) defined in (22.12),
all same-color comparisons on retained segments outside
\(\mathcal E\) are among those exceptions. Let \(M\) count these segments.
Choose \(A_2\ge1\) so that the sum of the preceding exceptional counts, including (22.3), is at most \(A_2\omega n^3R^{0.21}\). Cauchy--Schwarz over at most \(D(P)R^{0.04}\) colors gives
\[
   M^2\le D(P)R^{0.04} A_2\omega n^3R^{0.21},
   \qquad
   \frac{M^2}{\omega^2n^4}
     \le\frac{A_2 C_* R^{0.25}}{\omega\sqrt L}
     \le A_2 C_* R^{-0.15}.
\]
The square root is at most \(\min(c_{\rm ret}/2,R^{-0.04})\)
for \(R\ge(A_1 C_*)^{15}\) with \(A_1\ge\max(A_2,(2/c_{\rm ret})^{5/3})\), since \(15(0.15-0.08)>1\).
Thus \(\mathcal E\) contains at least
\(c_{\rm ret}\omega n^2/2\) passing pairs. In particular the
space \(W_0\) of \S22.3, which has a long generator, has dimension
one, since the definition makes \(\mathcal E\) empty in higher
dimension.

For clarity, partition by the labels \((s_p,\psi([x_p]))\)
as in \S22.6. There are at most \(e^{R^{11}}\) labels.
By (22.12) each has at most \(e^{O(R^{0.01})}\) partner labels
in either role, and \(\mathcal E\) is a union of the corresponding
products. Those in \(\mathcal E\) with one part of relative size
less than \(e^{-R^{0.32}}\) have total area at most
\(2e^{O(R^{0.01})-R^{0.32}}\), by summing over the opposite part.
For such products with both parts of mass at least \(e^{-R^{30}}\)
the second bound of (22.2) makes the passing count
\(o(\omega n^2/R)\). For smaller parts the last bound gives at most
\(\omega n^2 R^{C_0} e^{2R^{11}-0.95 R^{30}}\) in total.
The first bound on the remaining products now gives
\(|\mathcal E|\gg n^2\).

Under the extra assumptions the passing count outside \(\mathcal E\)
is \(O(\omega n^2 R^{-0.04})\), by the estimate for \(M\) and the
unretained count. For the union of all parts of mass less than
\(e^{-R^{0.32}}\), its product with \(P\) therefore has passing
count \(O(\omega n^2R^{-0.04})\), including the negligible part
inside \(\mathcal E\). The lower bound in (22.2) makes the mass
of this union \(O(R^{-0.04})\) if it reaches the threshold,
and otherwise this is automatic. On products of the remaining
parts outside \(\mathcal E\) sum the same lower bound.
Hence \(|\mathcal E|\ge (1-O(R^{-0.04}))n^2\).
In either case fix a second point with at least the average number
of first partners. The fractional ideal and radius construction
of \cite[\S22.7]{price} applies to every one
of these partners via the same translation and division by
\(\gamma\ne0\). This proves both conclusions.
\end{proof}

\begin{proposition}[Fixed-coefficient Assertion B]\label{prop:fixedB}
Fix \(0<\delta<0.01\). For all sufficiently large \(n\)
under \eqref{eq:ab-distance} there is a subset of size at least
\(c_B(C,\delta)n\), where one may take \(c_B(C,\delta)=1/5\), admitting a box in the
sense of \cite[Definition 1.2]{price} of parameter \(L^\delta\)
and degree at most \(100W^2\). The size in the volume bound
is that of the subset. The logarithms \(L,W\) in the parameter
and degree bounds refer to the original size.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:fixedA} and then
Lemma~\ref{lem:ab-heights}. As in \cite[\S25]{price},
put \(a=\delta/100,\ \eta=a/10^5\), and take
\(0<\rho<\eta/10^4\) sufficiently small for the height lemma.
After this restriction use \(n,L,W\) temporarily for the retained
set and take
\[
    R=L^a,\qquad X=L^{1-\eta},\qquad H_*=\exp(2L^\rho).
\]
Here \(C_*=C\) denotes the original coefficient, so the new one is at most \(2C_*\).
The field is nonreal because \(n-1>2C_*n/\sqrt L\) for large \(n\) excludes collinearity. Its degree \(d\le200W^2=R^{o(1)}\)
is no larger than its initial degree. The height lemma gives (22.1),
\(\log M_1\ge L^{1-2\rho}\), the wide generation property,
and the required log-height bound \(H_*\) for points, generators
and offsets. Indeed the generators belong to \(2(P-P)\), and the offsets belong to \(A\subseteq P\) by (21.1). Thus their log sizes are at most \(\exp(L^\rho)+\log 4\le H_*\).
All subsequent size estimates can therefore use
\cite[Lemmas 23.1--23.3 and 24.1]{price}.

In particular the exclusions and lists in \cite[\S\S25.1--25.2]{price}
apply without a distance hypothesis.
They control the joint list at the small primes in (22.3).
For the height bound, once at most \(\exp(R^{1.1})\) rotations
remain, the cost of those of height exceeding \(R^2\) is at most
\[
 n^3 \exp(R^{1.1}+O(\kappa)-cR^2/d)
           =o(\omega n^3 R^{-100})
\]
by (22.4) on \(P-P\), whenever \(1/\omega\) grows at most
polynomially in \(R\). Here each source displacement and rotation
allows at most \(n^2\) choices of initial points.

When \(\log|\operatorname{disc} K|\ge R^{0.8}\), all pairs pass
and \(\omega=1\). In \S25.3, the mean \(O(dW)\) for the number
of eligible hits costs \(o(n^2)\) segments above the
\(\lceil d W^5\rceil\) cutoff. Thus at least \(n^2/2\) nonzero
segments remain for large \(n\). Color them by length.
The small multiplicities in (25.3) cost \(O(n^3R^{0.09})\)
comparisons. The large denominator estimate of \S25.3
costs at most \(n^3\exp(8\kappa+O(R^{0.13})-R^{0.5})\),
and the list there leaves at most \(\exp(R^{1.1})\)
rotations. This verifies the color and exception bounds of
Proposition~\ref{prop:fixed22}, since \(\sqrt L\ge R^{0.4}\).

In the other case use the one-sided prime tests of \S25.4.
Equations (25.4)--(25.5) and the passing proportion on rectangles
there use only the congruence estimates. In their notation,
\[
 \mu\le\log(X/R)+O(1),\qquad
 \omega=(1+o(1))e^{-\mu/2}.
\]
Since \(X\le L\), this gives
\(\omega\sqrt L\gg (RL/X)^{1/2}\ge R^{1/2}\).
Thus \(\omega\sqrt L\ge R^{0.4}\) eventually and \(1/\omega\)
is polynomially bounded in \(R\), with \(a\) fixed. The first range
of (22.2) follows from the two-sided estimate of \S25.4.
The trivial count gives both other ranges after increasing the fixed
exponent \(C_0\).

The step sensitive to the number of lengths is the marking in
\S25.5. For a given length two segments are
incompatible if their orders disagree at some prime above \(p>Y\)
outside the preliminary exceptional set \(S_0\), with \(Y\) as
in \S25.2. The preliminary exclusions together with (25.3)
bound these incompatible comparisons by \(O(n^3R^{0.09})\).
Choose a reference in every nonempty class and mark its incompatible
partners as in Lemma~\ref{lem:ab-comparison}. The marked fraction is
\[
   \ll n^{-2}\sqrt{D(P)n^3R^{0.09}}
      \ll \sqrt{2C_*}\, L^{-1/4+0.045a}
      \ll_{C_*} L^{-0.249},
\]
since \(a<10^{-4}\). Unmarked segments at a length now agree
in all these very large prime orders.

Choose the avoided sides independently and uniformly.
A marked segment with \(J_0\) hits as in (25.5) passes with
probability at most \(2^{-J_0}\), including the case of a double
hit. For any sufficiently small fixed \(t>0\), H\"older's inequality
and (25.5) bound the expected marked passing fraction by
\[
 O_{C_*}(L^{-0.249t/(1+t)})
       \left(e^{-(1-2^{-1-t})\mu}+O(L^{-100})\right)^{1/(1+t)}.
\]
Divide by \(\omega\). The error is negligible since
\(\mu\le W+O(1)\). The exponent of \(L\) in the main term is
at most
\[
 \frac{-0.249t+(1+t)/2-1+2^{-1-t}}{1+t}.
\]
The numerator vanishes at zero and has derivative
\(-0.249+(1-\log 2)/2<0\) there. The ratio thus tends to zero.
Fix sides attaining this bound. The count (25.6) of \S25.5
is uniform in the sides, since the argument there uses only the
congruence tests and prime sums. Hence the fraction of passing
pairs with more than \(10\eta W\) of those hits, in units of all
\(n^2\) pairs, is at most \((1/10+o(1))\omega\). The preliminary
exclusions cost \(o(\omega n^2)\) by the estimates of \S\S25.1--25.2
and \(\omega\gg L^{-1/2}\). With the marking loss this leaves
at least \(\omega n^2/2\) segments for large \(n\).

For primes with \(e^X<p\le Y\) outside \(S_0\), the exclusions
leave at most one hit ideal over each prime. The squared length
\(v\tau v\) determines the conjugation orbit of that ideal.
At a fixed ideal the order of \(v\) is half the order of \(v\tau v\).
On a two-element orbit the squared length determines the sum of
the two orders, and only the choice of the occupied side remains.
For \(p>Y\) outside \(S_0\) the reference has fixed the orders.
In the tested range the avoided side fixes the allocation on
each exchanged pair. Thus the refinement by allocations
in \S25.6 uses at most
\[
       D(P)\,2^{10\eta W}\le D(P)R^{0.04}
\]
colors. This is a relative bound on colors per length. The ratio list
of \S25.6 has size at most \(\exp(R^{1.1})\), so the preceding
height estimate gives (22.3) with the allowed exceptions.
Proposition~\ref{prop:fixed22} now gives a positive fraction
in a box of parameter \(R^{20}\) in both cases.

In both cases take \(c_{\rm ret}=1/2\). On the first range of (22.2) the upper factor multiplying \(ab\) can be taken to be \(1+o(1)\), trivially in the first case and by \S25.4 in the second. Thus the proof of Proposition~\ref{prop:fixed22} gives at least \(\omega n^2/4\) passing pairs in \(\mathcal E\), hence \(|\mathcal E|\ge(1/4-o(1))n^2\) after discounting the negligible products. Averaging the second endpoint therefore gives at least \((1/4-o(1))n\) points in the box.
The relabeling lost \(o(n)\) of the original points, leaving at least one fifth of them for large \(n\). Changing the
volume bound to the actual final size costs \(O_{C,\delta}(1)\)
added to the parameter. Since \(R^{20}=L^{\delta/5}\), the resulting
parameter fits within the original \(L^\delta\) for sufficiently
large \(n\). The degree never increased. This proves the assertion.
\end{proof}

\section{Fixed-constant Assertions C and D, a bounded box, and rich lines}\label{sec:fixedCD}
\paragraph{Conventions.}
We keep the conventions of \S\ref{sec:notation}: \(C\ge1\) is fixed, \(|P|=n\), \(L=\log(2n)\), \(W=\log L\), and
\(\mathbf H(C)\) is the hypothesis \(D(P)\le Cn/\sqrt L\).
``Box of parameter \(T\) and degree \(d\)'' is \cite[Definition 1.2]{price}. We cite Price's statements, sections and
displayed equations by his numbering (version~1). \(A_1,A_2,\dots\) are absolute constants. When a cited proof is used
unchanged we say so. Every step where Price uses an upper bound on \(D(P)\) is listed and re-proved below. We
located these by a complete search of \cite[\S22 and \S\S26--32]{price}. The direct uses are:
\begin{itemize}
\item \S22: the hypothesis and the color count of Proposition 22.1, and the Cauchy--Schwarz step on colors in \S22.6,
  whose saving is reused at the end of \S22.6;
\item \S27: \S\S27.2--27.3 (color count and the Cauchy--Schwarz step), the reduction at the start of the proof of
  Proposition 27.1, and its use at the end of \S27.3;
\item \S28: the hypothesis of Proposition 28.1, the exclusion of a real box field at the start of its proof, the line
  cutoff in \S28.1, and the final Cauchy--Schwarz step in \S28.7;
\item \S30: the common-neighbor bound in \S30.3;
\item \S\S31--32: the relabelled hypothesis at the start of \S31, and the color counts at the start of \S32 and in \S32.4.
\end{itemize}
Further uses inherit these bounds: \(\mu_*\) from \(\mu\) in (28.2), and the rectangle estimate in \S29.1 and in the proof
of Proposition 30.1.
The lemmas of \S\S9--17 called from these sections in the \emph{box range}
(Propositions 9.2, 15.1 and 17.1, and \S11 under the rectangle hypothesis of \S11.1) carry no
hypothesis on \(D(P)\); the distance hypothesis enters them only in the unrestricted range \(S=L\), which is
treated in Part I.

Price's Proposition 22.1 at constant \(C\) is Proposition~\ref{prop:fixed22} of Part I.

\subsection{Terminal count (Price, Prop.~27.1) at constant \texorpdfstring{\(C\)}{C}}
\begin{lemma}\label{lem:term}
\cite[Proposition 27.1]{price} holds as stated, and its proof never needs an upper bound on \(D(P)\). In particular
\eqref{eq:t1} below,
\(D(P)\ge A_3^{-1}\,n\omega/T^{116}\) (the first inequality of \cite[(27.1)]{price}), holds for every box of parameter \(T\) (large) and degree \(d\le(\log T)^3\) with \(T^{112}\le L^{1/2}\), as in \cite[\S26 and Proposition 27.1]{price}.
If moreover \(\mathbf H(C)\) holds and \(T\ge T_1(C):=(A_3C)^{1/54}\), then
\begin{equation}\label{eq:t2}
  \omega\le T^{170}/\sqrt L,\qquad \log L-341\log T\le\mu\le\log L+O(1),
\end{equation}
which is \cite[(27.2)]{price}.
\end{lemma}
\begin{proof}
Price's comparison in \cite[\S27.3]{price} of the lower bound \(c\omega^2n^4/D(P)\) with the upper bound
\(O(\omega n^3T^{116})\) gives
\begin{equation}\label{eq:t1}
  D(P)\ge A_3^{-1}n\omega T^{-116}.
\end{equation}
This uses no upper bound on \(D(P)\), so we run it directly and do not make Price's reduction to \(D(P)\le n/\sqrt L\) at the start of his proof.
\begin{itemize}
\item The lower bound \(c\omega^2n^4/D(P)\) is Cauchy--Schwarz over the \(\le D(P)2^{2/\theta}\) colors (\S\S27.2--27.3).
\item The upper bound \(O(\omega n^3T^{116})\) (\S27.3) uses only the box, the degree hypothesis
  \(d\le(\log T)^3\), and \S26.
\end{itemize}
Both hold for every \(D(P)\).
Under \(\mathbf H(C)\), \eqref{eq:t1} gives
\(\omega\le A_3C\,T^{116}/\sqrt L\le T^{170}/\sqrt L\) once \(T^{54}\ge A_3C\). The bounds on \(\mu\) then follow
verbatim from the end of \S27.3: \(\log\omega=-\mu/2+O(de^{-X})\) gives \(\mu\ge\log L-340\log T-o(1)\), and the
upper bound is from (23.1).
\end{proof}

\subsection{Comparisons on rectangles (Price, Prop.~28.1) at constant \texorpdfstring{\(C\)}{C}}
\begin{lemma}\label{lem:rect}
\cite[Proposition 28.1]{price} holds with its hypothesis \(D(P)\le n/\sqrt L\) replaced by \(\mathbf H(C)\), provided
\(T\ge T_2(C):=\max\big(T_1(C),(A_4C)^{1/99000}\big)\) and \(L\ge C^4\).
\end{lemma}
\begin{proof}
Four places use the distance hypothesis.

\emph{(a) The weights.} The bound \eqref{eq:t2} enters \(\mu_*\) through \cite[(28.2)]{price}. By Lemma~\ref{lem:term}
it holds for \(T\ge T_1(C)\). Raising the lower prime cutoff from \(T^{100}\) to \(Y=T^{1000}\) loses at most
\(900\log T+O(1)\) in the reciprocal sum, by (23.1). Since \(341+900<1300\), this gives (28.2), and then (28.3)
holds unchanged.

\emph{(a\('\)) The real case} (start of the proof of Proposition 28.1)\emph{.} If \(K\subset\mathbb R\), the \(n\) points are collinear and give at least
\(n-1\) distances. This exceeds \(Cn/\sqrt L\), since \(L\ge C^4\) and \(n\) is large.

\emph{(b) The line cutoff} (\S28.1)\emph{.} A line containing \(m\) points of \(P\) gives \(m-1\) distinct distances from
an extreme point, so \(m\le D(P)+1\le Cn/\sqrt L+1=:m_0\). Count ordered pairs on lines with more than \(L^{0.17}\) points.
By Szemer\'edi--Trotter, at most \(A_5(n^2k^{-3}+nk^{-1})\) lines contain at least \(k\) points. Dyadic summation over
\(L^{0.17}\le k\le m_0\) gives at most
\[
  A_6\big(n^2L^{-0.17}+nm_0\big)\le A_6\big(n^2L^{-0.17}+Cn^2L^{-1/2}+n\big)\le 2A_6\,n^2L^{-0.17}
\]
such pairs, since \(L^{0.33}\ge C\) and \(n\) is large. This is Price's bound \(O(n^2L^{-0.17})\), with the implicit
constant now \(2A_6\). The rest of \S28.1, and \S\S28.2--28.6, do not use \(D(P)\).

\emph{(c) The final Cauchy--Schwarz step} (\S28.7)\emph{.} With \(D(P)\le Cn/\sqrt L\) in place of \(n/\sqrt L\),
\[
  \rho^2\le A_7C\sqrt L\,e^{-\mu_*/2}\big(\eta^{1/5}+e^{-T^3}+L^{-0.015}\big).
\]
By (28.2), \(\sqrt Le^{-\mu_*/2}\le T^{650}\). Since \(\rho^2\ge S^{-0.04}=T^{-4\cdot10^6}\), we obtain
\(\eta^{1/5}\ge S^{-0.04}/(A_7CT^{650})-e^{-T^3}-L^{-0.015}\). For \(T\ge(A_4C)^{1/99000}\) with \(A_4\ge4A_7\), the
first term is \(\ge 4S^{-0.041}\). The two error terms are \(\le S^{-0.041}\), because \(S\le L^{0.001}\) gives
\(L^{-0.015}\le S^{-15}\). Hence \(\eta\ge S^{-0.205}>S^{-0.60}\).
\end{proof}

\begin{lemma}\label{lem:deg}
\cite[Proposition 29.1]{price} holds under \(\mathbf H(C)\) for \(T\ge T_2(C)\).
\end{lemma}
\begin{proof}
Its only input that uses the distance bound is the whole-square comparison count from Proposition 28.1 (\S29.1),
which Lemma~\ref{lem:rect} supplies. The lattice inputs of \S29 do not involve \(D(P)\). With it, the entropy cost is still \(A=O(\log T)\) (\S29.1). The rest of the proof
(\S29.2) is unchanged.
\end{proof}

\begin{lemma}\label{lem:diff}
\cite[Proposition 30.1]{price} holds under \(\mathbf H(C)\) for \(T\ge T_2(C)\) with \(T^{50}\ge A_8C\).
\end{lemma}
\begin{proof}
The only use of \(D(P)\) is in \S30.3: \(|\mathcal D|\le D(P)e^{T^{\xi/10}}\le n\omega e^{T^{\xi/10}}\).
By (26.6) with \(Y=X=T^{100}\), we have \(\omega\ge A_8^{-1}T^{50}/\sqrt L\). So under \(\mathbf H(C)\),
\(D(P)\le Cn/\sqrt L\le A_8C\,T^{-50}n\omega\le n\omega\). All other steps of the proof are unchanged; they use the
rectangle bound, supplied by Lemma~\ref{lem:rect}.
\end{proof}

\subsection{Assertions C and D at constant \texorpdfstring{\(C\)}{C}}
\begin{proposition}[Assertion \(\mathrm C_C\)]\label{prop:C}
There are absolute \(\delta_0>0\), \(C_0\), \(A_9\), and \(T_3(C):=(A_9C)^{10^{9}}\) with the following property. Suppose
\(\mathbf H(C)\), and that \(P\) admits a box of parameter \(T\) and degree \(d\le(\log T)^3\), with
\(T_3(C)\le T\le L^{\delta_0}\). Then a subset of size at least \(n(1-C_0/(\log T)^4)\) admits a box of parameter
\(\sqrt T\) and degree at most \((\log\sqrt T)^3\). The field of the new box is a conjugation-stable subfield \(K'\subseteq K\) of
the field \(K\) of the given box. The new coordinates are obtained from the given ones by \(z\mapsto(z-q)/\gamma\), with \(q\) a
point of the subset and \(\gamma\in K^\times\).
\end{proposition}
\begin{proof}
Follow Price's proof of Assertion C in \cite[\S\S31--32]{price}, with these changes.
\begin{enumerate}
\item \emph{\S\S28--30} are applied to \(P\) under \(\mathbf H(C)\). They are valid by Lemmas~\ref{lem:rect}--\ref{lem:diff}
  because \(T\ge T_3(C)\ge T_2(C)\) and \(T^{50}\ge A_8C\).
  The condition \(L\ge C^4\) holds because \(L\ge T^{1/\delta_0}\ge T_3(C)^{1/\delta_0}\). After the relabelling below, \S\S28--30
  are not used again. On \(P'\) only \S27 (item 3) and Proposition 22.1 (item 4) are applied. In any case, for \(A_9\) large,
  \(T_3(C)\ge\max(T_1(2C),T_2(2C))\), so every threshold at constant \(2C\) is covered.
\item \emph{Relabelling} (start of \S31)\emph{.} After deleting \(O(n/(\log T)^{12})\) points the new set \(P'\) has
  \(n'\ge n/2\) and \(L'\le L\). So \(D(P')\le D(P)\le Cn/\sqrt L\le 2Cn'/\sqrt{L'}\); that is, \(\mathbf H(2C)\) holds for
  \(P'\). (In Price this step is exactly what the slack \(1/2\) in his hypothesis \(D(P)\le n/(2\sqrt L)\) is for.)
\item \emph{\S27 afresh at \(T=2T_{\rm old}\)} (start of \S31)\emph{.} Use Lemma~\ref{lem:term} with \(2C\); this needs
  \(T\ge T_1(2C)\).
\item \emph{\S32 colors} (start of \S32 and \S32.4)\emph{.} There are at most \(D(P')R^{0.04}\) colors. Proposition 22.1 is applied in the form
  of Proposition~\ref{prop:fixed22} with \(2C\), which needs \(R=(2T_{\rm old})^{1/10000}\ge(2A_1C)^{15}\). This holds for
  \(T_{\rm old}\ge T_3(C)\) with \(A_9\ge2A_1\).
\item \emph{Field.} Proposition~\ref{prop:fixed22} puts the points into a conjugation-stable subfield \(K'\subseteq K\), via the coordinate
  change \(p\mapsto(p-q)/\gamma\) of \cite[\S22.7]{price}, with \(q\) fixed and \(\gamma\ne0\). For any \(p\ne q\), we have
  \(p-q\in K\) and \((p-q)/\gamma\in K'\subseteq K\), so \(\gamma\in K^\times\).
\end{enumerate}
No other step of \S\S31--32 involves \(D(P)\). The estimates \(\omega_*\sqrt L\ge R^{0.4}\) and
\(\omega/\omega_*\ll T^{50}\) (\S32.4) and the two-sided passing bounds (\S32.3) are independent of \(D(P)\).
The conclusion at the end of \S32.4 then follows verbatim, at every fixed \(T_{\rm old}\ge T_3(C)\). The \(R\to\infty\) notation of
Proposition 22.1 does not mean that \(T\) must tend to infinity at the stopping index.
\begin{itemize}
\item Price's Assertion C is stated for \(T\) above an absolute threshold.
\item The end of \S32.4 records that, in the improvement step (where \(R=(2T_{\rm old})^{1/10000}\) and \(d\le(\log T_{\rm old})^3\)), every
  requirement is either a lower threshold on \(T_{\rm old}\) or a consequence of the scale restriction \(T_{\rm old}\le L_{\rm old}^{\delta_0}\).
\item Our only additional requirements are the \(C\)-dependent thresholds above. All of them are implied by \(T_{\rm old}\ge T_3(C)\).\qedhere
\end{itemize}
\end{proof}

\begin{remark}[Assertion \(\mathrm D_C\)]
Price's Assertion D is the lower bound \(D(P)\ge(n/\sqrt L)\exp(-T^{110})\), which he deduces from (27.1). By
Lemma~\ref{lem:term}, (27.1) holds for every \(D(P)\), so Assertion D holds as stated and needs no change. In the inverse
direction, (27.1) is used only to deduce (27.2) under \(\mathbf H(C)\).
\end{remark}

\subsection{Iteration to a bounded parameter}
We use Part I. Proposition~\ref{prop:fixedB}, which includes Proposition~\ref{prop:fixedA}, gives the following
for each fixed \(0<\delta<0.01\) and \(n\ge n_B(C,\delta)\): under \(\mathbf H(C)\), after a direct similarity a subset of
size \(\ge c_Bn\) admits a box of parameter \(L^\delta\) and degree \(\le100W^2\). Here one may take the absolute constant
\(c_B=1/5\). We fix \(\delta_0=10^{-13}\) (as Price suggests at the end of \S32) and \(\delta=\delta_0/4\).

\begin{proposition}[Bounded box]\label{prop:iter}
There are \(T_*(C)<\infty\), an absolute \(c_*>0\) and \(n_*(C)\) such that the
following holds for \(n\ge n_*(C)\). If \(\mathbf H(C)\) holds, then after a direct similarity a subset \(P_*\subseteq P\)
with \(|P_*|\ge c_*n\) admits a box of parameter \(T_\infty\le T_*(C)\) and degree \(\le(\log T_*(C))^3\).
One may take \(c_*=c_B/2=1/10\) and
\[
  T_*(C)=\max\Big(T_{\rm abs},\ T_3(C_{\rm it}),\ \exp\big((32C_0/15)^{1/4}\big)\Big),\qquad C_{\rm it}:=2C/c_B=10C,
\]
where \(T_{\rm abs}\) is the absolute threshold of Assertion C.
\end{proposition}
\begin{proof}
\emph{Start.} Apply Proposition~\ref{prop:fixedB}. This gives \(P_0\) with \(n_0=|P_0|\ge c_Bn\) and a box of
parameter \(L^{\delta}\). Enlarge the parameter to \(T_0:=(\log 2n_0)^{\delta_0/2}\ge L^\delta\); enlarging preserves the
box conditions (\cite[Definition 1.2]{price}). For large \(n\) we have \(100W^2\le(\log T_0)^3=(\delta_0/2)^3(\log\log 2n_0)^3\) and
\(T_0>T_*(C)\).

\emph{Constants along the iteration.} Every set \(P_i\) produced below satisfies \(P_i\subseteq P\) and
\(n_i:=|P_i|\ge c_Bn/2\). So \(L_i\le L\) and
\[
  D(P_i)\le D(P)\le Cn/\sqrt L\le Cn/\sqrt{L_i}\le C_{\rm it}n_i/\sqrt{L_i}.
\]
That is, \(\mathbf H(C_{\rm it})\) holds for every \(P_i\).

\emph{Steps.} Put \(T_{i+1}=\sqrt{T_i}\). While \(T_i>T_*(C)\), apply Proposition~\ref{prop:C} with constant \(C_{\rm it}\) to
\(P_i\). Its hypotheses hold:
\begin{itemize}
\item \(T_i\ge T_3(C_{\rm it})\) and \(T_i\) is above Price's absolute threshold;
\item \(T_i\le T_0\le(\log 2n_i)^{\delta_0}\) for large \(n\);
\item \(d_i\le(\log T_i)^3\), inductively.
\end{itemize}
It returns \(P_{i+1}\) with \(n_{i+1}\ge n_i(1-C_0/(\log T_i)^4)\), a box of parameter \(T_{i+1}\), and degree
\(\le(\log T_{i+1})^3\).

\emph{Stopping.} Stop at the first \(j\) with \(T_j\le T_*(C)\); it exists because \(T_i\to1\). Since
\(\log T_i=2^{j-1-i}\log T_{j-1}\) and \(T_{j-1}>T_*(C)\),
\[
  \sum_{i<j}\frac{C_0}{(\log T_i)^4}\le\frac{C_0}{(\log T_{j-1})^4}\sum_{k\ge0}2^{-4k}
     \le\frac{16C_0}{15(\log T_*)^4}\le\frac12 .
\]
So \(n_j\ge n_0/2\ge c_Bn/2\). This also justifies the inductive claim \(n_i\ge c_Bn/2\) used above. Take
\(P_*=P_j\) and \(T_\infty=T_j\le T_*(C)\).
\end{proof}

\subsection{Normalization of a bounded box}
\begin{lemma}\label{lem:norm}
Let \(V\subset\mathbb C\), \(|V|=m\ge2\), admit a box of parameter \(T\) and degree \(d\) with field \(K\). Then:
\begin{enumerate}
\item \(K\) belongs to the finite set \(\mathcal F(T)\) of conjugation-stable fields \(K\subset\mathbb C\) with
  \(\log|\operatorname{disc}K|\le T\) (Hermite--Minkowski).
\item There are \(M=M(T)\) and a direct similarity \(\phi(z)=\gamma z+\beta\) of \(\mathbb C\) (\(\gamma\in\mathbb C^\times\)) such
  that \(\phi(V)\subseteq\Oc_K\) and \(|\sigma\phi(z)|\le Mm^{1/d}\) for every \(z\in V\) and every embedding
  \(\sigma:K\to\mathbb C\).
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Price's Definition 1.2 records the degree \(d\) of \(K\). The cutoff \(d\le(\log T)^3\) of Assertions C and D is a separate
hypothesis, and no separate bound on the degree is needed here. Indeed \(\log|\operatorname{disc}K|\le T\) and Minkowski's lower bound
\(|\operatorname{disc}K|\ge(\pi/4)^d(d^d/d!)^2\) (for \(d\ge2\)), which gives \(d\ll1+T\). Hermite's theorem then leaves finitely many
fields, each with finitely many embeddings into \(\mathbb C\). (In our application Proposition~\ref{prop:iter} also
supplies \(d\le(\log T_*)^3\).)

(2) The box comes after a direct similarity (Price's Definition 1.2), which we include in \(\phi\). Let \(\mathfrak a\) and \(R_\sigma\) be
the box ideal and radii.
\begin{itemize}
\item \emph{Denominators.} Put \(N_T:=\operatorname{lcm}(1,\dots,\lfloor e^T\rfloor)\). Then \(N_Tz\in\mathfrak a\) for
  all \(z\in V\).
\item \emph{Class representative.} Fix, for each \(K\in\mathcal F(T)\), integral representatives of the ideal classes
  with norm at most the Minkowski bound. Write \(\mathfrak a=\lambda\mathfrak b\) with \(\lambda\in K^\times\) and
  \(\mathfrak b\) a fixed representative. Then \(z\mapsto N_Tz/\lambda\) maps \(V\) into \(\mathfrak b\subseteq\Oc_K\).
  Here \(K\subset\mathbb C\) via the identity embedding, so multiplication by \(\lambda^{-1}\) is the direct
  similarity \(w\mapsto\lambda^{-1}w\) of the plane.
\item \emph{Radii.} The new radii are \(R'_\sigma=N_TR_\sigma/|\sigma\lambda|\), and
  \[
    \prod_\sigma R'_\sigma=N_T^d\prod_\sigma R_\sigma\,\frac{N\mathfrak b}{N\mathfrak a}\le N_T^d\,me^T\,N\mathfrak b,
  \]
  using \(|N_{K/\mathbb Q}\lambda|=N\mathfrak a/N\mathfrak b\) and the box volume bound of Price's Definition 1.2.
\item \emph{Units.} Index the archimedean places \(v\) with \(e_v=1\) for real and \(e_v=2\) for complex places. Put
  \(t_v=\frac1d\log\prod_\sigma R'_\sigma-\log R'_v\), so that \(\sum_ve_vt_v=0\). By Dirichlet's unit theorem the
  vectors \((\log|\sigma_v\varepsilon|)_v\), \(\varepsilon\in\Oc_K^\times\), form a lattice spanning
  \(\{x:\sum e_vx_v=0\}\). Choose \(\varepsilon\) with \(|\log|\sigma_v\varepsilon|-t_v|\le c_K\) for all \(v\), where
  \(c_K\) is the diameter of a fundamental domain. Multiplication by \(\varepsilon\) is again a direct similarity of
  the plane and preserves \(\Oc_K\). The radii become \(R''_v\le e^{c_K}(\prod_\sigma R'_\sigma)^{1/d}\).
\item \emph{Conclusion.} With \(\phi\) the composite, every \(z\in V\) satisfies
  \(|\sigma\phi(z)|\le e^{c_K}N_T(e^TN\mathfrak b)^{1/d}m^{1/d}\). Here \(c_K\) and \(N\mathfrak b\) are bounded over
  the finite set \(\mathcal F(T)\). This gives \(M(T)\).
\end{itemize}
Equality of radii at conjugate embeddings is preserved at every step; it is not needed below.
\end{proof}

\subsection{Rich lines}
\begin{lemma}\label{lem:lines}
Let \(K\subset\mathbb C\) be a conjugation-stable field with \(K\not\subset\mathbb R\), of degree \(d\), and let \(\tau\) be
complex conjugation restricted to \(K\). Let \(\theta\in\Oc_K\setminus\{0\}\) and \(s\ge1\). Let
\(V\subseteq\Oc_K\) satisfy \(|\sigma z|\le s\) for all \(z\in V\) and all \(\sigma\). Then:
\begin{enumerate}
\item The lines of \(\mathbb C\) parallel to \(\theta\) that meet \(V\) number at most
  \(N_\theta:=(1+4\sqrt d\,s\,|\theta|_K)^{d/2}\), where \(|\theta|_K=\max_\sigma|\sigma\theta|\).
\item Each such line contains at most \((1+4\sqrt d\,s)^{d/2}\) points of \(V\) when \(\theta=1\), and at most
  \(N_\theta\) points in general.
\end{enumerate}
\end{lemma}
\begin{proof}
Let \(K^\pm=\{y\in K:\tau y=\pm y\}\). Since \(\tau\) is an automorphism of order 2 (because \(K\not\subset\mathbb R\)),
\(\dim_{\mathbb Q}K^\pm=d/2\).

(1) Two points \(z,z'\) lie on a common line parallel to \(\theta\) iff \((z-z')/\theta\in\mathbb R\). Since
\(\theta\tau\theta=|\theta|^2>0\), this holds iff \((z-z')\tau\theta\in\mathbb R\cap K=K^+\). That is, iff
\(\psi(z)=\psi(z')\) with \(\psi(z):=z\tau\theta-\tau(z\tau\theta)\in\Oc_K\cap K^-\). For every \(\sigma\),
\(|\sigma\psi(z)|\le2s|\theta|_K\).

Embed \(K\otimes\mathbb R\) in \(\mathbb R^d\) by the Minkowski map \(j\). Then \(\Lambda^-:=j(\Oc_K\cap K^-)\) is a lattice
of rank \(d/2\) in the subspace \(j(K^-\otimes\mathbb R)\). Its nonzero vectors have Euclidean norm \(\ge1\), since a
nonzero algebraic integer has \(\max_\sigma|\sigma y|\ge|N y|^{1/d}\ge1\). The values \(j(\psi(z))\) lie in the ball of
radius \(2\sqrt ds|\theta|_K\) of that subspace. A lattice of rank \(k\) with minimum distance \(\ge1\) has at most
\((1+2r)^k\) points in a ball of radius \(r\) (disjoint balls of radius \(1/2\)). Hence there are at most \(N_\theta\)
values of \(\psi\).

(2) For \(\theta=1\), the points on one line differ by elements of \(\Oc_K\cap K^+\) bounded by \(2s\) at every
embedding. The same packing argument applies in \(j(K^+\otimes\mathbb R)\). For general \(\theta\), the points of one
line are determined by \(\psi'(z):=z\tau\theta+\tau(z\tau\theta)\in\Oc_K\cap K^+\) once \(\psi(z)\) is fixed, so the same
count applies.
\end{proof}

\subsection{Theorem A}
\begin{theorem}[Theorem A]\label{thm:A}
For every \(C\ge1\) there are \(c_1=c_1(C)>0\), \(M=M(C)\), and a finite set
\(\mathcal K_C\) of nonreal conjugation-stable number fields \(K\subset\mathbb C\) such that the following holds. If
\(|P|=n\) and \(D(P)\le Cn/\sqrt{\log(2n)}\), then:
\begin{enumerate}
\item After a direct similarity, at least \(c_1n\) points of \(P\) lie in \(\Oc_K\) for some \(K\in\mathcal K_C\), with
  every conjugate of modulus at most \(Mn^{1/d}\) (\(d=[K:\mathbb Q]\)).
\item Some line contains at least \(c_1\sqrt n\) points of \(P\).
\item For each of two non-parallel directions there are at least \(c_1\sqrt n\) parallel lines, each containing at least
  \(c_1\sqrt n\) points of \(P\).
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Small \(n\).} Take \(c_1\le1/n_*(C)\) and include \(\mathbb Q(i)\) in \(\mathcal K_C\). For \(n<n_*(C)\) we have
\(c_1n<1\) and \(c_1\sqrt n<1\).
\begin{itemize}
\item Part 1: translate one point to \(0\in\Oc_{\mathbb Q(i)}\); it has modulus \(0\le Mn^{1/2}\).
\item Parts 2 and 3: the horizontal and vertical lines through that point each contain \(\ge1\) point.
\end{itemize}
Let \(n\ge n_*(C)\).
\begin{itemize}
\item \emph{Part 1.} By Proposition~\ref{prop:iter}, a subset \(P_*\), \(|P_*|\ge c_*n\), admits a box of parameter
  \(T_\infty\le T_*\) and degree \(\le(\log T_*)^3\). Enlarging the parameter to \(T_*\) preserves the box conditions
  (Price's Definition 1.2). Lemma~\ref{lem:norm} with \(m=|P_*|\le n\) then gives (1), with \(M=M(T_*)\) and
  \[
    \mathcal K_C=\{K\in\mathcal F(T_*):K\not\subset\mathbb R,\ [K:\mathbb Q]\le(\log T_*)^3\}\cup\{\mathbb Q(i)\},
  \]
  provided the field \(K\) of the box is nonreal (next item). \(\mathbb Q(i)\) is needed only for small \(n\).
\item \emph{The field is nonreal.} If \(K\subset\mathbb R\), the \(\ge c_*n\) points of \(\phi(P_*)\) are collinear and
  determine at least \(c_*n-1\) distances. Enlarging \(n_*(C)\) if necessary, this exceeds \(Cn/\sqrt L\) for
  \(n\ge n_*(C)\).
\item \emph{Parts 2 and 3.} Apply Lemma~\ref{lem:lines} to \(V=\phi(P_*)\) with \(s=Mn^{1/d}\), for \(\theta=1\) and
  for one fixed nonreal \(\theta\in\Oc_K\) (chosen once per \(K\in\mathcal K_C\); finitely many choices). The lines
  parallel to \(\theta\) number at most
  \[
    N_\theta\le(1+4\sqrt d\,M\,|\theta|_K)^{d/2}\,n^{1/2}=:A_\theta\sqrt n .
  \]
  By Lemma~\ref{lem:lines}(2) each line holds at most \(A_\theta\sqrt n\) points of \(V\). The lines with fewer than
  \(c_*n/(2A_\theta\sqrt n)\) points of \(V\) carry at most \(c_*n/2\) points in total, so the remaining lines carry at
  least \(c_*n/2\) points. Hence there are at least \((c_*n/2)/(A_\theta\sqrt n)\) of them, each with at least
  \(c_*\sqrt n/(2A_\theta)\) points.

  The directions \(1\) and \(\theta\) are not parallel. Undoing the similarity \(\phi\) maps lines to lines.
  Take \(c_1\le\min_{K,\theta}c_*/(2A_\theta)\).\qedhere
\end{itemize}
\end{proof}

\begin{remark}[Dependence on \(C\)]
All thresholds in Proposition~\ref{prop:fixed22}, Lemmas~\ref{lem:term}--\ref{lem:diff} and Proposition~\ref{prop:C} are polynomial in \(C\). Hence
\(T_*(C)\ll\mathrm{poly}(C)\) (recall \(C_{\rm it}=10C\)), and the field degree is \(O\big((\log(2C))^3\big)\). The constant
\(c_*=1/10\) does not depend on \(C\). Any effectivity of \(c_1(C)\) is inherited from the size thresholds of Part~I, which we do not
make explicit. The size threshold is much larger:
\(n_*(C)\ge n_B(C,\delta_0/4)\). To meet the condition \(R=L^{\delta/100}\ge(A_1\cdot2C)^{15}\) of Proposition~\ref{prop:fixed22},
we choose the size threshold so that \(\log(2n)\ge(2A_1C)^{1500/\delta}\) in the relabelled set. So the choice
\(c_1\le1/n_*(C)\) makes \(c_1(C)\) very small, although it is still positive.
\end{remark}

\section{Every point of \texorpdfstring{$P$}{P}: denominators, heights and curves}\label{sec:every-point}

We keep the conventions of \S\ref{sec:notation}: $C\ge1$ is fixed, $P\subset\mathbb C$ has $n$ points, $L=\log(2n)$, and
$D(P)\le Cn/\sqrt L$. We assume the conclusion of Theorem~\ref{thm:A}: after a direct
similarity there are a field $K\in\mathcal K_C$ and a set $U\subseteq P\cap\mathcal O_K$ with
\begin{equation}\label{eq:B-core}
  |U|\ge c_1 n,\qquad |\sigma x|\le M\,B\quad(x\in U,\ \sigma:K\to\mathbb C),\qquad B=n^{1/d},\ d=[K:\mathbb Q],
\end{equation}
where $c_1>0$ and $M\ge1$ depend only on $C$. All implied constants below may depend on
$C$ and on $K$; since $\mathcal K_C$ is finite they depend on $C$ alone. We write $A\ll B$ or
$A\lesssim B$ for $A\le c\,B$ with such a constant, and $A\asymp B$ for $A\ll B\ll A$.

\subsection{Coordinates}\label{sub:B-coordinates}
Complex conjugation $\tau$ maps $K$ to itself and is nontrivial on $K$ because $K\not\subset\mathbb R$.
Its fixed field is $F=K\cap\mathbb R$, so $[K:F]=2$ and $m:=[F:\mathbb Q]=d/2$. Fix $\omega=\omega_K\in\mathcal O_K\setminus F$, chosen once for each field of the finite list $\mathcal K_C$,
independently of $P$ and $n$. (This $\omega$ is unrelated to the passing density $\omega$ of Parts~I and~II.)
Then $K=F\oplus F\omega$, and we write
\[
  z=z_1+z_2\,\omega,\qquad \varphi(z)=(z_1,z_2)\in F^2\qquad(z\in K).
\]
The $\mathcal O_F$-module $\varphi(\mathcal O_K)$ contains $\mathcal O_F^2$ with finite index $f_0$, so
$f_0\varphi(\mathcal O_K)\subseteq\mathcal O_F^2$. Replacing $P$ by $f_0P$ (a homothety, which changes neither
$D(P)$ nor the conclusions up to constants) we may and do assume $\varphi(U)\subseteq\mathcal O_F^2$, with $M$ replaced by $f_0M$.

The relative norm and its polar form are
\[
  N(z)=z\,\tau z,\qquad \beta(z,z')=\tfrac12\bigl(z\,\tau z'+z'\,\tau z\bigr)\qquad(z,z'\in K).
\]
Both take values in $F$. With $t_0=\omega+\tau\omega\in\mathcal O_F$ and $\nu=\omega\,\tau\omega\in\mathcal O_F$ the Gram matrix
of $\beta$ in the coordinates $\varphi$ is
\[
  G=\begin{pmatrix}1&t_0/2\\ t_0/2&\nu\end{pmatrix},\qquad \det G=\nu-\tfrac{t_0^2}{4}=-\tfrac14(\omega-\tau\omega)^2\neq0 .
\]
The matrix $2G$ has entries in $\mathcal O_F$. At the given embedding $K\subset\mathbb C$, conjugation is $\tau$, so
\begin{equation}\label{eq:B-euclid}
  |z-z'|^2=N(z-z'),\qquad \operatorname{Re}\bigl(z\,\overline{z'}\bigr)=\beta(z,z')\qquad(z,z'\in K).
\end{equation}

Let $\rho_1,\dots,\rho_r$ be the embeddings $F\to\mathbb C$ up to complex conjugation, with $\rho_1$ the
inclusion $F\subset\mathbb R$. Put $e_\rho=1$ if $\rho$ is real and $e_\rho=2$ otherwise, so $\sum_\rho e_\rho=m$.
For $z\in K$ write $\rho z=(\rho z_1,\rho z_2)\in F_\rho^2$ with $F_\rho\in\{\mathbb R,\mathbb C\}$ and
$\|\rho z\|=\max(|\rho z_1|,|\rho z_2|)$. Each $\rho$ has two extensions $\sigma,\sigma\tau$ to $K$, and
$\sigma z=\rho z_1+\rho z_2\,\sigma\omega$. Since $\sigma\omega-\sigma\tau\omega=\sigma(\omega-\tau\omega)\neq0$, solving this
$2\times2$ system gives
\begin{equation}\label{eq:B-norms}
  \|\rho z\|\asymp\max\bigl(|\sigma z|,|\sigma\tau z|\bigr).
\end{equation}
In particular~\eqref{eq:B-core} gives $\|\rho x\|\ll B$ for $x\in U$ and every $\rho$.

\begin{definition}[Denominator and height]\label{def:B-dh}
For $z\in K$ let $\mathfrak d(z)=\{a\in\mathcal O_F:\ a\varphi(z)\in\mathcal O_F^2\}$, an integral ideal of $\mathcal O_F$, and
$Q(z)=N_{F/\mathbb Q}\mathfrak d(z)$. Put $h_\rho(z)=\max(1,\|\rho z\|/B)$ and
$H(z)=\prod_\rho h_\rho(z)^{e_\rho}$.
\end{definition}

\begin{theorem}[Every point]\label{thm:B-points}
There are $n_1$ and $J$ depending only on $C$ such that for $n\ge n_1$ every $z\in P$ lies in $K$ and
satisfies $Q(z)H(z)\le J\sqrt L$. Here, and in the rest of this section, $P$ is placed by the similarity of Theorem~\ref{thm:A}
followed by the homothety of \S\ref{sub:B-coordinates}, and $Q$, $H$ and the coordinates $\varphi$ refer to the fixed $\omega=\omega_K$.
\end{theorem}

\subsection{Two lattice lemmas}
For a fractional ideal $\mathfrak a$ of $F$ the covolume of $\mathfrak a$ in $F\otimes\mathbb R=\prod_\rho F_\rho$ is
$2^{-r_2}|d_F|^{1/2}N\mathfrak a$, where $r_2$ is the number of complex $\rho$.

\begin{lemma}[Counting in a box]\label{lem:B-count}
There is $c_F$ such that for every fractional ideal $\mathfrak a\supseteq\mathcal O_F$ and all $s_\rho\ge1$,
\[
  \#\{\lambda\in\mathfrak a:\ |\rho\lambda|\le s_\rho\ \text{for all }\rho\}\le c_F\,(N\mathfrak a)^{-1}\prod_\rho s_\rho^{e_\rho}.
\]
\end{lemma}
\begin{proof}
Use the sup-norm $|\lambda|_\infty=\max_\rho|\rho\lambda|$ on $F\otimes\mathbb R\cong\mathbb R^m$, and fix a fundamental domain $\Pi\ni0$
of $\mathcal O_F$ of sup-diameter $\delta_F$, so every point of $\Pi$ has sup-norm at most $\delta_F$. Since $\mathfrak a\supseteq\mathcal O_F$, the group $\mathfrak a$ is the union of
$[\mathfrak a:\mathcal O_F]=(N\mathfrak a)^{-1}$ cosets $\lambda_0+\mathcal O_F$. In one coset the translates $\lambda+\Pi$ of the counted
$\lambda$ are disjoint and lie in the box with radii $s_\rho+\delta_F\le(1+\delta_F)s_\rho$, so comparing volumes bounds their number
by $(1+\delta_F)^m2^{r_1}(2\pi)^{r_2}|d_F|^{-1/2}\prod_\rho s_\rho^{e_\rho}$, where $r_1$ is the number of real $\rho$. Summing over the cosets gives the claim.
\end{proof}

\begin{lemma}[Balancing by units]\label{lem:B-units}
There is $\kappa_F\ge1$ such that for every nonzero $v\in F^2$ some unit $\eta\in\mathcal O_F^\times$ satisfies
\[
  \kappa_F^{-1}R(v)\le\|\rho(\eta v)\|\le\kappa_F R(v)\quad\text{for all }\rho,\qquad
  R(v):=\Bigl(\prod_\rho\|\rho v\|^{e_\rho}\Bigr)^{1/m}.
\]
\end{lemma}
\begin{proof}
$R(\eta v)=R(v)$ for units since $\prod_\rho|\rho\eta|^{e_\rho}=1$. The vector $(\log(\|\rho v\|/R(v)))_\rho$ lies in the
hyperplane $\sum_\rho e_\rho x_\rho=0$, and by Dirichlet's theorem the vectors $(\log|\rho\eta|)_\rho$ form a lattice of
full rank in it. Choose $\eta$ so that $(\log|\rho\eta|+\log(\|\rho v\|/R(v)))_\rho$ lies in a fixed fundamental domain.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B-points}}
Fix $z\in P$.

\emph{Step 1: many equidistant pairs.} Let $E(z)$ be the number of ordered pairs $(x,y)\in U^2$ with $x\neq y$ and
$|z-x|=|z-y|$. The distances $|z-x|$, $x\in U$, take at most $D(P)+1$ values (including $0$ when $z\in U$).
If $m_\ell$ is the number of $x\in U$ at distance $\ell$, then $\sum_\ell m_\ell=|U|$ and by Cauchy--Schwarz
\begin{equation}\label{eq:B-E-lower}
  E(z)=\sum_\ell m_\ell(m_\ell-1)\ge\frac{|U|^2}{D(P)+1}-|U|\ge\frac{c_1^2}{2C}\,n\sqrt L\qquad(n\ge n_1),
\end{equation}
because $|U|^2/(D(P)+1)\ge c_1^2n^2/(Cn/\sqrt L+1)=(1-o(1))\,c_1^2n\sqrt L/C$ and $|U|\le n=o(n\sqrt L)$.

\emph{Step 2: $z\in K$.} For a direction, that is a real line $\ell$ through $0$, at most $|U|$ of these pairs have
$y-x\in\ell$: given $x$, the point $y$ is the reflection of $x$ in the line through $z$ perpendicular to $\ell$.
By~\eqref{eq:B-E-lower}, $E(z)>|U|$ for large $n$, so there are equidistant pairs $(x,y)$, $(x',y')$ whose differences
$a=y-x$ and $b=y'-x'$ satisfy $a/b\notin\mathbb R$. The condition $|z-x|^2=|z-y|^2$ reads
$a\bar z+\bar a z=y\bar y-x\bar x$, and similarly for $(x',y')$. The determinant of this system in $(z,\bar z)$ is
$\bar a b-a\bar b=-2i\operatorname{Im}(a\bar b)\neq0$, and all coefficients lie in $K$ because $K$ is conjugation-stable.
Hence $z\in K$.

\emph{Step 3: one direction.} Write $\varphi$ also for differences. Every nonzero $v\in\mathcal O_F^2$ spans an $F$-line $Fv$.
Fix integral representatives $\mathfrak b_1,\dots,\mathfrak b_h$ of the ideal classes of $F$. For each $F$-line $\Lambda\subset F^2$ choose
$v_\Lambda\in\Lambda\cap\mathcal O_F^2$ whose coordinate ideal $\mathfrak c(v_\Lambda)=v_{\Lambda,1}\mathcal O_F+v_{\Lambda,2}\mathcal O_F$ is one of the
$\mathfrak b_i$; this is possible and determines $v_\Lambda$ up to a unit. By Lemma~\ref{lem:B-units} we choose the unit so that
$\|\rho v_\Lambda\|\asymp R_\Lambda:=R(v_\Lambda)$ for all $\rho$. Since some coordinate of $v_\Lambda$ is a nonzero element of $\mathcal O_F$,
$R_\Lambda\gg1$.

Let $(x,y)$ be an equidistant pair with $\varphi(y-x)\in\Lambda$. Then $\varphi(y-x)=\lambda v_\Lambda$ with
$\lambda\in\mathfrak c(v_\Lambda)^{-1}\supseteq\mathcal O_F$, and $\|\rho(y-x)\|\ll B$ gives $|\rho\lambda|\ll B/R_\Lambda$. As
$|N_{F/\mathbb Q}\lambda|\ge N\mathfrak c(v_\Lambda)^{-1}\gg1$, also $R_\Lambda\ll B$. By Lemma~\ref{lem:B-count} with
$s_\rho=\max(1,c\,B/R_\Lambda)\ll B/R_\Lambda$ there are $\ll(B/R_\Lambda)^m$ choices of $\lambda$.

Fix $\lambda$. Expanding $N(z-y)=N(z-x-\lambda v_\Lambda)$ with~\eqref{eq:B-euclid} gives
\begin{equation}\label{eq:B-bisector}
  2\beta(z-x,v_\Lambda)=\lambda N(v_\Lambda),\qquad\text{equivalently}\qquad 2\beta(z,v_\Lambda)=\beta(x+y,v_\Lambda).
\end{equation}
The first form says that $\varphi(x)$ lies on the affine $F$-line $\{\xi:\ \xi^{\mathsf T}Gv_\Lambda=\beta(z,v_\Lambda)-\lambda N(v_\Lambda)/2\}$.
Put $w=2Gv_\Lambda\in\mathcal O_F^2$ and $u=(-w_2,w_1)$. Since $2G$ is integral and invertible, $\mathfrak c(w)$ lies between
$\det(2G)\mathfrak c(v_\Lambda)$ and $\mathfrak c(v_\Lambda)$, so $N\mathfrak c(u)\asymp1$, and $\|\rho u\|\asymp\|\rho v_\Lambda\|\asymp R_\Lambda$. Two points of
$\varphi(U)$ on this line differ by an element of $Fu\cap\mathcal O_F^2=\mathfrak c(u)^{-1}u$ of size $\ll B$ at every $\rho$, so
Lemma~\ref{lem:B-count} bounds the number of such $x$ by $\ll(B/R_\Lambda)^m$. Since $y=x+\lambda v_\Lambda$, we conclude
\begin{equation}\label{eq:B-per-line}
  \#\{(x,y):\ \text{equidistant},\ \varphi(y-x)\in\Lambda\}\ll(B/R_\Lambda)^{2m}=n\,R_\Lambda^{-2m}.
\end{equation}

\emph{Step 4: admissible lines.} Call $\Lambda$ admissible if some equidistant pair has $\varphi(y-x)\in\Lambda$. By the second form
of~\eqref{eq:B-bisector}, with $\varphi(x+y)\in\mathcal O_F^2$ and $2G$ integral,
\begin{equation}\label{eq:B-adm}
  4\beta(z,v_\Lambda)\in\mathcal O_F,\qquad |\rho\,\beta(z,v_\Lambda)|\ll B R_\Lambda\quad\text{for all }\rho .
\end{equation}

\emph{(a) Finite places.} Let $\Lambda\neq\Lambda'$ be admissible, with representatives $v=v_\Lambda$, $v'=v_{\Lambda'}$. The two linear
forms $\xi\mapsto\xi^{\mathsf T}Gv$ and $\xi\mapsto\xi^{\mathsf T}Gv'$ have matrix $A=(v\ v')^{\mathsf T}G$ with
$\det A=\det(v,v')\det G\neq0$. By Cramer's rule $\varphi(z)=\operatorname{adj}(A)\,(\beta(z,v),\beta(z,v'))^{\mathsf T}/\det A$. The matrix
$2\operatorname{adj}(A)$ is integral and $4\det G=4\nu-t_0^2=:\Delta\in\mathcal O_F\setminus\{0\}$, so by~\eqref{eq:B-adm}
$g\det(v,v')\,\varphi(z)\in\mathcal O_F^2$ with the fixed element $g=8\det G=2\Delta$. Hence $g\det(v,v')\in\mathfrak d(z)$ and
\begin{equation}\label{eq:B-finite}
  |N_{F/\mathbb Q}\det(v,v')|\gg Q(z).
\end{equation}

\emph{(b) Infinite places.} For each $\rho$ put $g_\rho=(\rho G)(\rho z)\in F_\rho^2$, so $\|g_\rho\|\asymp\|\rho z\|$ and
$\rho\beta(z,v)=g_\rho^{\mathsf T}\rho v$. Let $k_\rho=(-g_{\rho,2},g_{\rho,1})$. For nonzero $a,b\in F_\rho^2$ let
$\delta_\rho(a,b)=|\det(a,b)|/(|a||b|)$ be the chordal distance of $[a],[b]$ in $\mathbb P^1(F_\rho)$ (Euclidean norms). Then
$|g_\rho^{\mathsf T}\rho v|=|\det(k_\rho,\rho v)|$, and~\eqref{eq:B-adm} gives
\begin{equation}\label{eq:B-strip}
  \delta_\rho(k_\rho,\rho v_\Lambda)\ll\frac{BR_\Lambda}{\|\rho z\|R_\Lambda}\ll h_\rho(z)^{-1}\qquad\text{whenever }h_\rho(z)>1 .
\end{equation}
Let $c\ge1$ be the implied constant in~\eqref{eq:B-strip}. So every admissible $\Lambda$ lies in the product
$\mathcal S=\prod_\rho S_\rho$, where $S_\rho=\mathbb P^1(F_\rho)$ if $h_\rho(z)\le c$ (in particular if $\|\rho z\|<B$, which includes
$\rho z=0$), and otherwise $S_\rho\subseteq\mathbb P^1(F_\rho)$ is the ball of chordal radius $r_\rho=c/h_\rho(z)$ about $[k_\rho]$
(here $k_\rho\neq0$). Put $r_\rho=1$ in the first case. These sets do not depend on $\Lambda$, and $r_\rho=\min(1,c/h_\rho(z))$.

\emph{(c) Packing.} Fix a dyadic $R\ge1$ and let $\mathcal A_R$ be the admissible $\Lambda$ with $R\le R_\Lambda<2R$. For distinct
$\Lambda,\Lambda'\in\mathcal A_R$, \eqref{eq:B-finite} and $\|\rho v\|\asymp R$ give
\[
  \prod_\rho\delta_\rho(\rho v_\Lambda,\rho v_{\Lambda'})^{e_\rho}\ge c'\,\frac{|N_{F/\mathbb Q}\det(v_\Lambda,v_{\Lambda'})|}{R^{2m}}\ge\eta_0:=c''\,\frac{Q(z)}{R^{2m}}
\]
with constants $c',c''>0$ depending only on $C$. Indeed, for nonzero $a,b$ we have
$|\rho\det(a,b)|=\delta_\rho(\rho a,\rho b)\,|\rho a|\,|\rho b|$, and $\prod_\rho(|\rho v_\Lambda|\,|\rho v_{\Lambda'}|)^{e_\rho}\ll R^{2m}$.
If $2^m\prod_\rho r_\rho^{e_\rho}<\eta_0$ then $|\mathcal A_R|\le1$, because two points of $\mathcal S$ are within $2r_\rho$ at every $\rho$.
Otherwise choose $t\in(0,1]$ with $2^m t^m\prod_\rho r_\rho^{e_\rho}=\eta_0/2$ and cover each $S_\rho$ by $O(t^{-e_\rho})$ balls of
radius $tr_\rho$. This is possible because the chordal metric on $\mathbb P^1(\mathbb R)$, respectively $\mathbb P^1(\mathbb C)$, is up to a
constant factor the chord metric of a round circle, respectively a round $2$-sphere, so a maximal $tr_\rho$-separated subset of $S_\rho$
has $O(t^{-e_\rho})$ elements by comparing areas. Each product cell contains at most one element of $\mathcal A_R$, since two elements
in one cell would have $\prod_\rho\delta_\rho^{e_\rho}\le2^mt^m\prod_\rho r_\rho^{e_\rho}=\eta_0/2$. Since $\prod_\rho r_\rho^{e_\rho}\ll H(z)^{-1}$, in both cases
\begin{equation}\label{eq:B-count-lines}
  |\mathcal A_R|\ll1+\frac{R^{2m}}{H(z)Q(z)} .
\end{equation}

\emph{Step 5: conclusion.} Every equidistant pair lies in some admissible $\Lambda$, and $1\ll R_\Lambda\ll B$. By~\eqref{eq:B-per-line}
and~\eqref{eq:B-count-lines}, summing over $O(\log B)\le O(L)$ dyadic values of $R$,
\[
  E(z)\ll\sum_{R}\Bigl(1+\frac{R^{2m}}{H(z)Q(z)}\Bigr)\frac{n}{R^{2m}}\ll n+\frac{nL}{H(z)Q(z)} .
\]
Together with~\eqref{eq:B-E-lower} this gives $H(z)Q(z)\le J\sqrt L$ for $n\ge n_1$. \qed

\subsection{The sharp logarithmic exponent for individual points}

\begin{theorem}\label{thm:sharp-product}
Under the hypotheses of Theorem~\ref{thm:B-points}, with $\omega=\omega_K$
chosen once per field independently of $P$ and $n$, uniformly in $z\in P$,
\[
 Q(z)H(z)\le L^{\log 2-1/2}\exp\bigl(O_C(\sqrt W)\bigr).
\]
The power $\log 2-1/2$ is sharp as a general exponent, already for $\mathbb Q(i)$.
\end{theorem}
\begin{proof}
Fix $z$ and abbreviate $Q=Q(z)$ and $H=H(z)$. We use $QH\ll\sqrt L$ from
Theorem~\ref{thm:B-points}. Write $\Delta=4\det G=-(\omega-\tau\omega)^2$ and
\[
 J_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad R_G=J_0(2G).
\]
Since $GJ_0G$ is skew-symmetric and $J_0^{\mathsf T}GJ_0=(\det G)G^{-1}$,
we have $\beta(R_Gv,v)=0$, $N(R_Gv)=\Delta N(v)$ and $\det R_G=\Delta$.
For an admissible line use the balanced vector $v=v_\Lambda$ of Step~3 above.
As $R_Gv$ spans the $\beta$-orthogonal complement of $v$, each pair with difference
in that direction gives by~\eqref{eq:B-bisector} unique $\lambda,\mu\in F$ with
\[
 y-x=\lambda v,\qquad x+y-2z=\mu R_Gv,\qquad
 4N(x-z)=N(v)(\lambda^2+\Delta\mu^2).
\]
For fixed $v$, both $\lambda$ and $\mu$ range over translates of fixed bounded-denominator
modules. More precisely, for a fixed positive integer $a_0$ we have
$a_0\lambda,a_0Q\mu\in\mathcal O_F$, and $a_0(\mu-\mu_0)\in\mathcal O_F$ for any one solution $\mu_0$.
Indeed $\mathfrak c(v)$ is in a fixed list and $\mathfrak c(R_Gv)\supseteq\Delta\mathfrak c(v)$,
so $a_0$ may be chosen in every $\Delta\mathfrak c(v)$. We used $Q\varphi(z)\in\mathcal O_F^2$.
For $R\le R_\Lambda<2R$, put $S=B/R$. For every $\rho$ we have
$|\rho\lambda|,|\rho(\mu-\mu_0)|\ll S$ by taking differences and using
$\|\rho v\|,\|\rho R_Gv\|\asymp R$.

\emph{Primes and a typical first endpoint.}
Use the split primes $\mathfrak p$ of $F$ in $K$ away from $2a_0Q\Delta$, and write
$q=N_{F/\mathbb Q}\mathfrak p$. For $1<X\le B$ set
\[
 Y_X=X^{1/(2000dW)},\qquad
 \mathcal P_X=\{\mathfrak p\ \text{as above}:q\le Y_X\}.
\]
For elements $s\in F$ integral at these primes write $\nu_X(s)$ for the number of primes in
$\mathcal P_X$ where $s$ reduces to zero. We use the split-prime estimate
$\sum_{q\le y,\ \mathfrak p\ {\rm split}}1/q=\frac12\log\log y+O_K(1)$ for $y\ge 2$,
which follows from Mertens' theorem in $K$~\cite[Theorem~1 (B1)]{garcialee}
by separating inert and ramified primes
(each split prime contributes twice and the inert contribution is bounded).
Deleting primes dividing any nonzero integral ideal of norm $\le n^{O(1)}$ costs at most
$O_K(1+\log W)$ in this sum. Indeed the primes of norm $\le L^2$ cost this much by Mertens
in $F$~\cite[Theorem~1 (B1)]{garcialee} (classical Mertens for $F=\mathbb Q$),
and only $O(L)$ further primes can divide the ideal.
This bound applies separately to the primes dividing $2a_0Q\Delta$ and to the
additional primes dividing $N(v)$ omitted in the second sieve below.

For $x$ in a full integral coordinate box containing $\varphi(U)$, the event
$\mathfrak p\mid N(x-z)$ has residue density
$u_{\mathfrak p}=2/q-1/q^2$. Indeed the norm form factors into two independent linear forms
modulo $\mathfrak p$, since $-\Delta$ is a nonzero square there. Here the box is a cube of
integer coefficients in an integral basis of $\mathcal O_F^2$, of side $\asymp B$.
For any one or two primes of $\mathcal P_B$ the probabilities differ from the corresponding
density or product of densities by $O(Y_B^2/B)$, by tiling the cube by residue cubes of side
$q$ or $qq'$ and using the Chinese remainder theorem. Hence the mean of $\nu_B(N(x-z))$
is at most $W+O(1)$ and the variance is $O(W)$, since the aggregate error is $O(Y_B^4/B)$.
As $U$ occupies a positive fraction of the cube, Chebyshev's inequality supplies $U'\subseteq U$
with $|U'|\ge |U|/2$ and
\[
 \nu_B(N(x-z))\le W+O_C(\sqrt W)\qquad(x\in U').
\]
The argument of Step~1 applied to $U'$ gives $\gg n\sqrt L$ ordered equidistant pairs from $U'$.

\emph{A short sieve.}
We specify the counting estimate used twice below. Take $L^4\le X\le B$, and let the ambient
points be a coset of an additive subgroup of $\mathcal O_F^2$ containing $b\mathcal O_F^2$,
where $b=1$ or $Q$. Thus $b$ is coprime to every marking prime, since $\mathcal P_X$
excludes the prime divisors of $Q$. Use a real parallelepiped in the embedding space of dimension $d=2m$,
of volume $V$, obtained from the unit cube by an affine map whose linear part has least
singular value $\gg X/\sqrt L$. Write $A$ for $V$ divided by the covolume of the subgroup.
For every prime of $\mathcal P_X$, possibly omitting primes dividing one further ideal of norm
$\le n^{O(1)}$, mark any $2q-1$ residue pairs modulo $\mathfrak p$. If $r$ is the number of
marks at a point, then
\begin{equation}\label{eq:short-weight}
 \sum_{\rm points}2^{-r}\ll A\, W^{O(1)}(\log X)^{-1/2}.
\end{equation}

To prove this, retain each marking prime independently with probability $1/2$ and count points
with no retained mark. Bonferroni's upper bound at the even order $k=2\lceil10W\rceil\le20W+2$
after expectation bounds the sum by the alternating sum over subsets $I$ of at most $k$ primes
of $(-1/2)^{|I|}$ times the count marked at all primes of $I$.
Put $N_I=\prod_{\mathfrak p\in I}q\le Y_X^k\le X^{1/(50d)}$ for large $n$.
Each half-open fundamental cell of $bN_I\mathcal O_F^2$ has exactly the fraction
$\prod_{\mathfrak p\in I}u_{\mathfrak p}$ of its ambient points marked at all these primes.
Indeed the subgroup contains $b\mathcal O_F^2$ with $b$ invertible at these primes,
so reduction onto the product of residue spaces is surjective with equal fibres
modulo $bN_I\mathcal O_F^2$, since $N_I\mathcal O_F\subseteq\prod_{\mathfrak p\in I}\mathfrak p$.
The cells have diameter $O_F(bN_I)$, so those meeting the boundary have total volume
$O(V bN_I\sqrt L/X)$, by pulling back to the unit cube. Since $b\le Q\ll\sqrt L$
and $N_I\le X^{1/50}$, bounding each such cell by its full marked count gives
\[
 A\Bigl(\prod_{\mathfrak p\in I} u_{\mathfrak p}\Bigr)\bigl(1+O(L X^{-49/50})\bigr)
\]
for the count. Put $s=\sum u_{\mathfrak p}/2$ over the marking primes. We have
$s\le W/2+O(1)$ and $s\ge\frac12\log\log X-O(1+\log W)$ from the split-prime estimate.
The latter error includes the primes dividing $2a_0Q\Delta$ and any additional
omissions allowed above. The lower bound is trivial if $Y_X<2$.
The total relative error against $A$ is $O(L X^{-49/50}e^s)=O(L^{-1})$.
The truncated main sum differs from $\prod(1-u_{\mathfrak p}/2)\le e^{-s}$ by at most
$\sum_{j>k}s^j/j!\ll L^{-2}$. This proves~\eqref{eq:short-weight}.

\emph{Counting pairs with the weight.}
Restrict first to dyadic $R$ with $R,S\ge L^4$. For the possible $v$ use the lattice
\[
 \{v\in\mathcal O_F^2:4\beta(z,v)\in\mathcal O_F\}.
\]
It contains $Q\mathcal O_F^2$ and has index $\gg Q$. In fact the image of
$v\mapsto4\beta(z,v)\bmod\mathcal O_F$ is a finite $\mathcal O_F$-submodule of
$F/\mathcal O_F$, hence of the form $\mathfrak b^{-1}/\mathcal O_F$ of size
$N\mathfrak b$, with annihilator $\mathfrak b$. For $u\in\mathfrak b$, $4uG\varphi(z)$
is integral, hence $2\Delta u\in\mathfrak d(z)$ by the adjugate of $2G$. Thus
$N\mathfrak b\gg Q$.
At each place $\|\rho v\|\ll R$ and $|\rho\beta(z,v)|\ll BR$ by~\eqref{eq:B-adm}.
Rotate coordinates unitarily (orthogonally at real places) to align one coordinate with the
linear functional $\rho\beta(z,\cdot)$ when nonzero. The region lies in a box with sides of
order $R$ and $R/h_\rho(z)$, repeated twice at complex places. Thus $V\ll R^d/H$.
By Theorem~\ref{thm:B-points}, $\max_\rho h_\rho(z)\le H\le QH\ll\sqrt L$,
so the shortest side is $\gg R/\sqrt L$. Apply~\eqref{eq:short-weight} with $X=R$, $b=Q$,
marking $N(v)=0$ modulo each prime. This gives
\[
 \sum_v 2^{-\nu_R(N(v))}\ll \frac{R^d W^{O(1)}}{QH\sqrt{\log R}} .
\]

For fixed $v$ enclose the integral variables $(a_0\lambda,a_0(\mu-\mu_0))$ in a cube of side $\asymp S$.
Mark $\lambda^2+\Delta\mu^2=0$ modulo the primes in $\mathcal P_S$ outside those dividing
$N(v)$. The excluded ideal $(N(v))$ has absolute norm $\ll R^d$ and is nonzero.
These marks again have density $u_{\mathfrak p}$ by the split condition and the invertibility
of $a_0$ at those primes. Their number $r'$ satisfies
$\nu_B(N(x-z))\ge\nu_R(N(v))+r'$ by the displayed factorization.
Each choice of the variables determines at most one pair. Using~\eqref{eq:short-weight}
with $X=S$, $b=1$, we conclude that
\[
 \sum_{\text{pairs at scale }R}2^{-\nu_B(N(x-z))}
 \ll \frac{n W^{O(1)}}{QH\sqrt{\log R\,\log(B/R)}} .
\]
The sum of $1/\sqrt{\log R\,\log(B/R)}$ over these dyadic scales is bounded, by splitting
at $\sqrt B$ and summing inverse square roots. The other $O(W)$ scales contribute
$O(nW)$ pairs even without weights, by~\eqref{eq:B-per-line} and~\eqref{eq:B-count-lines}.
Consequently the pairs in $U'$ give
\[
 n\sqrt L\ll nW+2^{W+O_C(\sqrt W)}\frac{n W^{O(1)}}{QH},
\]
which proves the upper bound.

For sharpness, Example~\ref{ex:outlier} applies to every similarity placing a fixed
positive proportion in a bounded integral box. It forces $K=\mathbb Q(i)$.
With $\omega=i$, $Q$ is the least positive integer clearing both coordinates, and
$H(z)\asymp\max(1,|z|/\sqrt n)$. For any fixed $\alpha,\beta>0$ with
$\alpha+\beta<\log 2-1/2$, the example gives points in these coordinates with
$Q(z)\gg L^\beta$ and $H(z)\gg L^\alpha$ simultaneously. Taking the sum of the
exponents arbitrarily close to $\log 2-1/2$ proves the claim.
\end{proof}

\subsection{Sharp covers by parallel lines and points on curves}

\begin{theorem}[Coordinate projections]\label{thm:projections}
Use the coordinates of \S\ref{sub:B-coordinates}, with $\omega=\omega_K$ chosen once per field,
independently of $P$ and $n$. For sufficiently large $n$, each of the two coordinates of points
of $P$ takes $O_C(\sqrt n)$ distinct values. More precisely, for each such projection $\pi$
and all $X\ge X_0(C)$,
\begin{equation}\label{eq:cover-tail}
 \bigl|\pi(\{z\in P:X\le Q(z)H(z)<2X\})\bigr|\le\sqrt n/X^2 .
\end{equation}
\end{theorem}

Here is the idea. For a point $z$ with $Q(z)H(z)$ large, many equal distances to the core
require many different ways of distributing prime factors between conjugate primes.
We restrict the distribution at intermediate primes by avoiding one of the two sides.
If many such $z$ have distinct first coordinates, we can make the choice separately for
each $z$ so that enough core points survive on average. The large height or denominator
then makes the surviving distances have bounded multiplicity at a fixed $z$.

\begin{proof}
Fix either coordinate, denoted by $\pi$. It suffices to prove~\eqref{eq:cover-tail}
and sum it over $X=2^j X_0(C)$ for $j\ge0$.
For bounded $Q(z)H(z)$ there are only $O(\sqrt n)$ coordinate values, with the constant
depending also on the bound. Indeed $Q(z)\pi(z)\in\mathcal O_F$ has all conjugates $O(B)$,
so use Lemma~\ref{lem:B-count} for each of the boundedly many possible integers $Q(z)$.

If no such thresholds for $n$ and $X$ exist, for each integer $j\ge1$ choose a
counterexample to~\eqref{eq:cover-tail} with $n\ge\max(j,n_1)$ and $X\ge j$.
Pass to a subsequence with the same field, using the finite list in Theorem~\ref{thm:A}.
Then $X\to\infty$ and $X\le J\sqrt L$ by Theorem~\ref{thm:B-points}.
Keep one pin for each of the more than $\sqrt n/X^2$ distinct projected values
and then the most frequent integer $Q_0<2X$ among their denominators $Q(z)$.
This gives sets $Z\subset P$ such that
\[
 X\le Q(z)H(z)<2X,\qquad Q(z)=Q_0\quad(z\in Z),\qquad
 \pi|_Z\ \text{injective},\qquad |Z|\ge\sqrt n/X^4 .
\]

\emph{Step 1. Choose one side for each pin.}
We specify the order of the choices. With the core data
$\mathcal D_0=(K,\omega,c_1,M)$ fixed, take a cube $\mathcal A$ of integral coefficients
in $\mathcal O_K$ of side $\asymp B$ containing $U$, and write $A=|\mathcal A|\asymp n$.
Fix $\kappa=1/(4d)$. Choose the tolerance $\epsilon$ in Step~2 and the slab width $r$ in
Step~3 small in terms of the core data, then $\delta>0$ small enough for Step~3.
Choose the moment order $k$ below and the truncation parameter $M_0$ in Step~2,
then take $\eta>0$ small enough for both steps.
Use split prime ideals $\mathfrak p$ of $F$ with
\[
 X^\delta<q:=N\mathfrak p\le n^\eta,\qquad \mathfrak p\nmid Q_0(\omega-\tau\omega)^2 .
\]
We write $\mathfrak P,\overline{\mathfrak P}$ for the two primes of $K$ above $\mathfrak p$.
Since $\mathfrak p\nmid Q_0$, both coordinates of $z\in Z$ are integral at $\mathfrak p$.
The two residues of $z$ determine its class modulo $\mathfrak p\mathcal O_K$.
In the common residue field the two equations for its coordinates have rows
$(1,\omega)$ and $(1,\tau\omega)$ reduced modulo $\mathfrak P$.
The determinant $\tau\omega-\omega$ is nonzero modulo $\mathfrak P$
since $\mathfrak p\nmid(\omega-\tau\omega)^2$,
so these residues determine $Q_0\pi(z)\bmod\mathfrak p$.
The finitely many primes dividing $(\omega-\tau\omega)^2$ are below the cutoff for large $X$.

For each $z$ and $\mathfrak p$ choose the side on which the residue of $z$ is
less frequent in $Z$, breaking ties arbitrarily. Denote its frequency (a proportion)
by $m_{\mathfrak p}(z)$. For independent uniform $z,z'\in Z$ let $I_{\mathfrak p}(z,z')$
be the indicator that the chosen sides and residues coincide. We claim
\begin{equation}\label{eq:cover-overlap}
 \mathbb E_{z,z'}\exp\Bigl(2\sum_{\mathfrak p} I_{\mathfrak p}(z,z')/q\Bigr)=1+o(1).
\end{equation}

In a block $Y<q\le Y^2$ write $S_Y=\sum I_{\mathfrak p}/q$.
Its expectation is at most $\sum \mathbb E_z m_{\mathfrak p}(z)/q$.
Here $\sum 1/q\ll1$ in the block by Mertens' theorem for $F$
\cite[Theorem~1 (B1)]{garcialee} (classical Mertens for $F=\mathbb Q$). Since we chose the
less frequent side, $m_{\mathfrak p}(z)>q^{-1/4}$ forces \emph{both} residues of $z$
to have frequency greater than $q^{-1/4}$. Each side has at most $q^{1/4}$ such
residues. Project all pairs of such residues by the preceding linear map to
obtain a set $E_{\mathfrak p}$ of at most $q^{1/2}$ possible values of
$Q_0\pi(z)\bmod\mathfrak p$. This set depends only on $Z$ and $\mathfrak p$
for the fixed projection. Let $b_{\mathfrak p}(z)$ indicate membership in $E_{\mathfrak p}$.

For any $j\le k$ distinct primes used here, with $k$ fixed and $\eta k<1/(2d)$, we have
\[
 \mathbb E_z\prod_{i=1}^j b_{\mathfrak p_i}(z)
   \ll X^{2m+4}\prod_{i=1}^j q_i^{-1/2}.
\]
In fact $Q_0\pi(z)$ ranges injectively in an integral coefficient cube of side $O(BX^2)$
in $\mathcal O_F$. Tile a containing cube by residue cubes of side $\prod_i q_i\le B$,
enlarging by at most one such side at each end. The Chinese remainder theorem gives the
stated fraction $\prod_i q_i^{-1/2}$ as an upper bound in each cube, and the number
of points in the enlarged cube is $O(\sqrt n X^{2m})$.
Consequently
\[
 \mathbb E_z\Bigl(\sum_{Y<q\le Y^2} b_{\mathfrak p}(z)/q\Bigr)^k
       \ll_k X^{2m+4}Y^{-k/2}.
\]
Indeed terms with $j$ distinct primes save $Y^{-j/2}$ from the preceding estimate and
$Y^{-(k-j)}$ from repeated reciprocal factors. Choose $k>4(2m+4)/\delta$.
For $Y\ge X^\delta$ the $k$-th root is $O_k(Y^{-1/4})$.
Since $m_{\mathfrak p}(z)\le q^{-1/4}+b_{\mathfrak p}(z)$,
this proves $\mathbb E S_Y\ll_k Y^{-1/4}$.
Since $S_Y\ll1$, telescope the exponential over successive blocks $Y_j=X^{\delta 2^j}$.
The expected increment from block $j$ is at most $\exp(O(j+1))\mathbb E S_{Y_j}$.
Their sum tends to zero, proving~\eqref{eq:cover-overlap}.

\emph{Step 2. Count survivors in the full lattice.}
Call $x\in\mathcal O_K$ a survivor at $z$ if it avoids the chosen residue at every
tested prime. Put $\Omega=\prod_{\mathfrak p}(1-1/q)$. Then
\begin{equation}\label{eq:cover-density}
 \Omega\gg\sqrt{\log X/L}.
\end{equation}
Indeed each split prime gives two primes of $K$ of the same norm, so Mertens' theorem in
$K$~\cite[Theorem~1 (B1)]{garcialee} bounds the sum of $1/q$ over the list by
$\frac12\log(\eta\log n/(\delta\log X))+O_K(1)$.
The ratio $|U|/A$ has a positive lower bound depending only on $\mathcal D_0$.

We record the elementary sieve estimate we need. For one or two fixed pins,
let $\Omega_*$ be the product of the local proportions surviving their combined exclusions.
The number of points surviving in $\mathcal A$ lies between
$(1-\epsilon)A\Omega_*$ and $(1+\epsilon)A\Omega_*$ if $\eta$ is sufficiently small.
The same estimate holds in any translate of a fixed full-dimensional parallelepiped
dilated by $B$, with $A$ replaced by its volume in integral-basis coordinates.
One may also impose a single residue class modulo an ideal of norm $X^{O(1)}$
supported away from the tested primes, dividing the main term by its norm.

For completeness, use the block inclusion--exclusion of \cite[\S26.3]{price}.
The block $2^{-j-1}\eta\log n<\log q\le2^{-j}\eta\log n$ has sum of local excluded
proportions bounded by a constant $C_K$, since each is at most $2/q$.
In this block let $U_j$ be the alternating inclusion--exclusion sum through order
$k_j=2(M_0+j)$, and $E_j$ the unsigned sum of order $k_j+1$, for an integer $M_0$.
The actual indicator lies between
$\prod U_j-\sum E_j\prod_{\ell\ne j}U_\ell$ and $\prod U_j$, by Bonferroni and $U_j\ge0$.
Under independent uniform local residues, every block survival probability is bounded
below by a positive constant and $\mathbb E E_j\le C_K^{k_j+1}/(k_j+1)!$.
Taking $M_0$ sufficiently large thus gives both means within relative error $\epsilon/2$
of $\Omega_*$. Every monomial uses primes with product of norms at most
$n^{\eta\sum_{j\ge0}(k_j+1)2^{-j}}=n^{\eta(4M_0+6)}\le n^{1/(4d)}$
by our choice of $\eta$.
Tile by integral coefficient cubes with this monomial's product of norms as side,
multiplied by the extra ideal norm if imposed. Each complete cube gives the exact
local density by the Chinese remainder theorem, since the rational integer $q$
annihilates the residue fields on both sides. Even with the extra residue class,
the boundary cubes occupy a fraction
\[
 O(n^{1/(4d)}X^{O(1)}/B)=O(n^{-3/(4d)}X^{O(1)})=O(n^{-1/(2d)})
\]
of the volume, uniformly in translations, since $X\le J\sqrt L$.
Bounding each by its full count thus gives this same relative error per monomial,
including the extra congruence if imposed. The sum of unsigned local means is at most
$O((1+\log\log n)\prod_{\mathfrak p}(1+2/q))$, a power of $L$, and
$\Omega_*^{-1}$ is at most a power of $L$ as well. This proves the estimate.

Let $f(x)$ be the fraction of pins at which $x$ survives. In $\mathcal A$ its mean is
at least $(1-\epsilon)\Omega$. For two pins the local survival factor is at most
$(1-1/q)^2$ unless their chosen side and residue coincide, when it is $1-1/q$.
Since $-\log(1-1/q)\le2/q$, the two-pin product is at most
$\Omega^2\exp(2\sum_{\mathfrak p}I_{\mathfrak p}/q)$.
By~\eqref{eq:cover-overlap} the mean square of $f$ is at most
$(1+\epsilon)(1+o(1))\Omega^2$. Hence
\[
 \sum_{x\in\mathcal A}(f(x)-\Omega)^2\le(3\epsilon+o(1))A\Omega^2 .
\]
By Cauchy--Schwarz, choosing $\epsilon$ small, $\sum_{x\in U}f(x)\ge|U|\Omega/2$.

\emph{Step 3. Discard two exceptional sets.}
At each pin $z$ we may discard from the survivors all $x$ failing
\begin{equation}\label{eq:cover-arch}
 |\sigma(x-z)|\asymp \max(B,|\sigma z|)\qquad\text{for every embedding }\sigma
\end{equation}
at a cost of at most $|U|\Omega/8$, with sufficiently generous fixed constants.
Indeed for $|\sigma z|$ larger than twice the bound for $|\sigma x|$ this is automatic.
Otherwise $|\sigma(x-z)|<rB$ restricts $x$ to a slab in $\mathcal A$ enclosed by a
translated parallelepiped of volume $O(rn)$. Apply Step~2 for small fixed $r>0$.
In particular we now have $x\ne z$.

Each split prime of $F$ outside the test list satisfies
$q\le X^\delta$, $\mathfrak p\mid Q_0$, or $q>n^\eta$.
For the first two categories let $\mathcal D$ consist of both primes of $K$ above them.
We may also discard those survivors for which
\begin{equation}\label{eq:cover-small}
 \sum_{\mathfrak P\in\mathcal D}
     \max(0,v_{\mathfrak P}(x-z))\log N\mathfrak P > \kappa\log X
\end{equation}
at a cost of at most $|U|\Omega/8$, by choosing $\delta$ small enough.
To see this, truncate each positive valuation at $\lceil\kappa\log X/\log N\mathfrak P\rceil$.
Exceeding the threshold before truncation implies reaching it after truncation.
Each exceptional survivor thus contributes at least $\kappa\log X$ to the truncated sum.
By Markov's inequality the exceptional count is at most the truncated sum over all
survivors divided by $\kappa\log X$.
Each condition $v_{\mathfrak P}(x-z)\ge e$ up to the cutoff is impossible or a single
residue class modulo $\mathfrak P^e$ of norm $X^{O(1)}$. Step~2 and summation over $e\ge1$
bound the truncated sum over survivors by
\[
 \ll A\Omega\sum_{\mathfrak P\in\mathcal D}\frac{\log N\mathfrak P}{N\mathfrak P-1}
 \ll A\Omega\bigl(\delta\log X+1+O_\delta(X^{-\delta}\log X)\bigr).
\]
Here the small-prime estimate follows from the elementary Chebyshev bound by
partial summation, and the sum of $\log N\mathfrak P$ above divisors of $Q_0$ is
$O(\log X)$. All constants in the coefficient of $\delta\log X$ are independent of
$\delta,\eta$. This justifies the choice of $\delta$ before $k$ and $\eta$.

\emph{Step 4. Bounded multiplicity at one pin.}
Some $z$ now has at least $|U|\Omega/4$ remaining survivors in $U$.
At fixed length $|x-z|$ the element $(x-z)\tau(x-z)$ is fixed. Thus the valuation of
$x-z$ is fixed at primes stable under $\tau$, and the sum of the two valuations is fixed
at every split pair. At a tested pair the chosen valuation is zero, so both are fixed.
There are only $O_\eta(1)$ possible allocations at the split pairs of norm $>n^\eta$.
Indeed $Q_0(x-z)$ is integral of absolute norm at most $n^{O(1)}$
by~\eqref{eq:B-norms} and $Q_0,H(z)\le2X\ll\sqrt L$.
Primes above $Q_0$ have norm at most $Q_0^d<n^\eta$ for large $n$, so at
larger norms the valuations of $Q_0(x-z)$ and $x-z$ agree.
Thus at most $O(1/\eta)$ factors with multiplicity occur in the large pairs,
and a pair with total order $j$ has $j+1\le2^j$ allocations.

If two different remaining points $x,y$ have the same length and large-prime allocation,
put $u=(y-z)/(x-z)$. By~\eqref{eq:cover-arch}, $|\sigma u|\ll1$ for all $\sigma$.
Outside $\mathcal D$ all valuations of $u$ are zero. At each prime of $\mathcal D$
a negative valuation of $x-z$ or $y-z$ is fixed by $z$, since $x,y$ are integral.
Thus by failure of~\eqref{eq:cover-small} the denominator ideal of $u$ has norm
$\le X^\kappa$. The denominator of $1-u$ is the same. Since $1-u\ne0$,
\[
 X^{-\kappa}\le |N_{K/\mathbb Q}(1-u)|\ll1,\qquad
 |\sigma(1-u)^{-1}|\ll X^\kappa .
\]
The numerator ideal of $1-u$ has norm $a\ll X^\kappa$, so $a/(1-u)\in\mathcal O_K$.
The identity $z=x+(y-x)/(1-u)$ gives $az\in\mathcal O_K$ and $|\sigma z|\ll BX^\kappa$.
It follows that $Q(z)\le(f_0a)^m$ and $H(z)\ll X^{m\kappa}$, hence
$Q(z)H(z)\ll X^{2m\kappa}=X^{1/4}$, a contradiction.
Therefore each distance has bounded multiplicity among these survivors. By
\eqref{eq:cover-density} we get $D(P)\gg_{\mathcal D_0} n\sqrt{\log X/L}$,
contradicting $\mathbf H(C)$ as $X\to\infty$.
More precisely, for $n$ sufficiently large in terms of $C$, the argument applies
uniformly for $X$ above a threshold depending only on the core data and
$X\le J\sqrt L$. Comparing the bounds gives $\log X\ll_{\mathcal D_0} C^2$.
Thus for $C\ge1$ one may take $X_0(C)=\exp(A_0 C^2)$ with $A_0$ depending on
the core data, maximized over the finite field list of Theorem~\ref{thm:A}.
These data may themselves depend on $C$, so this gives no absolute bound
of the form $\log X_0(C)\le \mathrm{const}\cdot C^2$.
\end{proof}

\begin{corollary}[Covering by lines]\label{cor:B-cover}
The whole set $P$ is covered by $O_C(\sqrt n)$ lines parallel to the real axis,
and also by $O_C(\sqrt n)$ lines parallel to $\omega$.
\end{corollary}
\begin{proof}
Use the level sets of the second and first coordinates respectively.
\end{proof}

\begin{theorem}[Curves]\label{thm:B-curves}
Every nonzero real polynomial of degree at most $k$ in the two plane coordinates
vanishes at $O_C(k\sqrt n)$ points of $P$. In particular every line contains
$O_C(\sqrt n)$ points.
\end{theorem}
\begin{proof}
The real coordinate change $(s,t)\mapsto s+t\omega$ is invertible. In these coordinates
at most $k$ vertical lines are components of the zero set, since each contributes a
distinct linear factor. Each such line holds $O_C(\sqrt n)$ points by the second
projection bound. Each of the $O_C(\sqrt n)$ remaining occupied vertical lines meets
the zero set in at most $k$ points by univariate polynomial division.
\end{proof}

\section{All but \texorpdfstring{$\varepsilon n$}{epsilon n} points in one bounded box}\label{sec:thmC}

\begin{theorem}[Almost all points]\label{thm:C}
For every $C\ge1$ and $\varepsilon\in(0,1/2]$ there are $n_2$ and $M_\varepsilon$ such that the following holds for $n\ge n_2$. If $|P|=n$ and $D(P)\le Cn/\sqrt L$, then after a
direct similarity at least $(1-\varepsilon)n$ points of $P$ lie in $\mathcal O_{K}$, with every conjugate of modulus at most
$M_\varepsilon n^{1/d}$, where $K\in\mathcal K_C$ is the field of Theorem~\ref{thm:A} and $d=[K:\mathbb Q]$. In particular the field does not depend on
$\varepsilon$.
\end{theorem}

\begin{proof}
\emph{Step 1: the whole set in a box of parameter $O(\log L)$.} Apply Theorem~\ref{thm:A} and the homothety of
\S\ref{sub:B-coordinates}, and then Theorem~\ref{thm:B-points}: every $z\in P$ lies in $K$ and $Q(z)H(z)\le J\sqrt L$.
Since the integer $Q(z)=|\mathcal O_F/\mathfrak d(z)|$ annihilates $\mathcal O_F/\mathfrak d(z)$, it lies in $\mathfrak d(z)$; hence
$Q(z)\varphi(z)\in\mathcal O_F^2$ and $Q(z)z\in\mathcal O_F+\mathcal O_F\omega\subseteq\mathcal O_K$. Put
$m_z=Q(z)\le J\sqrt L$. By~\eqref{eq:B-norms} and $h_\rho(z)\le H(z)\le J\sqrt L$, every conjugate satisfies
$|\sigma z|\le c_KB\,J\sqrt L$ for a constant $c_K\ge1$. Take $\mathfrak a=\mathcal O_K$, all radii $R_\sigma=c_KBJ\sqrt L$, and
\[
  T_B=\max\bigl(\log|\operatorname{disc}K|,\ d\log(c_KJ\sqrt L)\bigr).
\]
Then $\prod_\sigma R_\sigma=(c_KJ\sqrt L)^d\,n\le ne^{T_B}N_K\mathfrak a$ and $m_z\le e^{T_B}$, so $P$ itself admits a box of
parameter $T_B$ and degree $d$ in the sense of Price's Definition~1.2. Note $T_B\ll_C\log L$.

\emph{Step 2: iteration.} Put $C_1=2C$ and
\[
  T_\varepsilon=\max\Bigl(T_{\mathrm{abs}},\ T_3(C_1),\ \exp\bigl((32C_0/(15\varepsilon))^{1/4}\bigr)\Bigr),
\]
with $T_{\mathrm{abs}}$, $T_3$, $C_0$ as in Proposition~\ref{prop:C}. Enlarge the parameter of the box of Step~1 to
$T^{(0)}=\max(T_B,T_\varepsilon^2)$; enlarging preserves the box conditions. Since $T^{(0)}=O_{C,\varepsilon}(\log L+1)$, for $n$
large we have $T^{(0)}\le(\log(2n'))^{\delta_0}$ uniformly for $n'\ge n/2$, so the scale restriction of Proposition~\ref{prop:C} holds
for every set $P^{(i)}$ below, and $d\le(\log T^{(0)})^3$. Starting from $P^{(0)}=P$, put $T^{(i+1)}=\sqrt{T^{(i)}}$ and, while $T^{(i)}>T_\varepsilon$, apply
Proposition~\ref{prop:C} with constant $C_1$ to $P^{(i)}$. Every $P^{(i)}$ is a subset of $P$ with $|P^{(i)}|\ge n/2$ (shown
below), so $D(P^{(i)})\le D(P)\le Cn/\sqrt L\le C_1|P^{(i)}|/\sqrt{\log(2|P^{(i)}|)}$; that is, $\mathbf H(C_1)$ holds for $P^{(i)}$.
The remaining hypotheses hold as in the proof of Proposition~\ref{prop:iter}. Proposition~\ref{prop:C} returns
$P^{(i+1)}\subseteq P^{(i)}$ with $|P^{(i+1)}|\ge|P^{(i)}|(1-C_0/(\log T^{(i)})^4)$, admitting a box of parameter $T^{(i+1)}$ and
degree at most $(\log T^{(i+1)})^3$.

Stop at the first $j$ with $T^{(j)}\le T_\varepsilon$. As in Proposition~\ref{prop:iter},
\[
  \sum_{i<j}\frac{C_0}{(\log T^{(i)})^4}\le\frac{16\,C_0}{15\,(\log T_\varepsilon)^4}\le\frac\varepsilon2 ,
\]
so $|P^{(j)}|\ge(1-\varepsilon/2)n\ge n/2$, which also justifies the induction. Thus at least $(1-\varepsilon)n$ points admit a box
of parameter at most $T_\varepsilon$ and degree at most $(\log T_\varepsilon)^3$.

\emph{Step 3: normalization.} Lemma~\ref{lem:norm} applied to $P^{(j)}$ and this box gives a direct similarity $\phi(z)=\gamma z+b$,
a field $K'$ with $[K':\mathbb Q]\le(\log T_\varepsilon)^3$ and $\log|\operatorname{disc}K'|\le T_\varepsilon$, and
$\phi(P^{(j)})\subseteq\mathcal O_{K'}$ with all conjugates at most $M'_\varepsilon|P^{(j)}|^{1/[K':\mathbb Q]}$. By Proposition~\ref{prop:C}, the field of each improved box is a conjugation-stable subfield of the field of the box
fed into the step, and each coordinate change is a similarity with coefficients in that field. By induction on $i$, $K'\subseteq K$.

\emph{Step 4: $K'=K$.} We may assume $\varepsilon\le c_1/2$, since the statement for smaller $\varepsilon$ implies it for larger. Let
$U$ be the core of Theorem~\ref{thm:A}, so $|U\cap P^{(j)}|\ge c_1n-\varepsilon n\ge c_1n/2$. The set $V=U\cap P^{(j)}$ lies in the
bounded box $\{x\in\mathcal O_K:\ |\sigma x|\le MB\}$, which meets every proper affine $\mathbb Q$-subspace of $K$ in
$O(n^{(d-1)/d})$ points: in a fixed integral basis the coordinates of these points are $O(B)$, and an affine subspace of dimension
at most $d-1$ meets this coordinate box in $O(B^{d-1})$ lattice points. Hence for large $n$ the differences $x-y$, $x,y\in V$, span $K$
over $\mathbb Q$. They satisfy $\gamma(x-y)=\phi(x)-\phi(y)\in K'$, so $\gamma K\subseteq K'$ and $[K':\mathbb Q]\ge d$. With
$K'\subseteq K$ this gives $K'=K$. Then $\gamma=\gamma\cdot1\in K$, so $\phi$ is a similarity defined over $K$, and the normalization
of Lemma~\ref{lem:norm} applied in $K$ gives the statement with $d=[K:\mathbb Q]$ and $M_\varepsilon$ depending on $C$ and
$\varepsilon$ only.
\end{proof}

\begin{remark}[A shorter route]\label{rem:C-short}
Theorem~\ref{thm:projections} gives Theorem~\ref{thm:C} without a second run of the box iteration. By~\eqref{eq:cover-tail}, for
dyadic $X\ge X_0(C)$ the points $z\in P$ with $X\le Q(z)H(z)<2X$ have both coordinates in sets of at most $\sqrt n/X^2$ values, and a
point is determined by its two coordinates, so there are at most $n/X^4$ such points. Choose a dyadic $X_\varepsilon\ge X_0(C)$ with
$\sum_{X\ge X_\varepsilon}X^{-4}\le\varepsilon$, the sum over dyadic $X$. Every other point has $Q(z)<X_\varepsilon$ and $H(z)<X_\varepsilon$.
With $m_\varepsilon=\operatorname{lcm}(1,\dots,\lceil X_\varepsilon\rceil)$ the integer $Q(z)$ divides $m_\varepsilon$, so
$m_\varepsilon\varphi(z)\in\mathcal O_F^2$ and $m_\varepsilon z\in\mathcal O_K$, and $|\sigma(m_\varepsilon z)|\ll m_\varepsilon X_\varepsilon B$ for every
embedding by~\eqref{eq:B-norms}. This is the conclusion of Theorem~\ref{thm:C}, in the coordinates of Theorem~\ref{thm:A} and in the
same field $K$.
\end{remark}

\section{The converse: arithmetic boxes have few distances}\label{sec:converse}

\begin{theorem}[Converse]\label{thm:converse}
Let $K\subset\mathbb C$ be a nonreal conjugation-stable number field of degree $d$ and let $M\ge1$. For $N\ge2$ put
\[
  \mathcal B_K(N,M)=\{x\in\mathcal O_K:\ |\sigma x|\le M N^{1/d}\ \text{for every embedding }\sigma:K\to\mathbb C\}.
\]
Then $|\mathcal B_K(N,M)|\asymp_{K,M}N$, and every subset $S\subseteq\mathcal B_K(N,M)$ satisfies
$D(S)\ll_{K,M}N/\sqrt{\log N}$.
\end{theorem}

Together with Theorems~\ref{thm:A} and~\ref{thm:C} this gives two implications. (i) If $D(P)\le Cn/\sqrt L$, then after a
similarity all but $\varepsilon n$ points of $P$ lie in a box $\mathcal B_K(n,M_\varepsilon)$ with $K$ from a finite list
(Theorem~\ref{thm:C}). (ii) Every subset of $\mathcal B_K(N,M)$ with $\gg N$ points is near-optimal. The two implications treat
exceptional points differently. First, (i) cannot in general keep all points of $P$ in a bounded integral box:
Example~\ref{ex:outlier} gives exceptional points that are far from the box and have large denominators. Second, (ii) does not allow
an unrestricted extra point: a point on none of the perpendicular bisectors of pairs of $\mathcal B_K(N,M)$ sees all points of the box
at distinct distances, so adding it gives at least $|\mathcal B_K(N,M)|\asymp N$ distances.

We keep the notation of \S\ref{sub:B-coordinates}: $F=K\cap\mathbb R$, $m=[F:\mathbb Q]=d/2$, $N(v)=v\,\tau v$ the relative
norm, and $\rho$ the embeddings of $F$ up to conjugation with weights $e_\rho\in\{1,2\}$. A prime $\mathfrak p$ of $F$ is
\emph{inert} if $\mathfrak p\mathcal O_K$ is prime.

\subsection{Squared distances are restricted norms}
For $x\neq y$ in $\mathcal B_K(N,M)$ put $v=x-y$ and $s=N(v)\in\mathcal O_F\setminus\{0\}$. By~\eqref{eq:B-euclid},
$|x-y|^2=\rho_1(s)$, so distinct distances give distinct $s$. If $\sigma$ extends $\rho$ then
$\rho(s)=\sigma(v)\,\sigma(\tau v)$, hence
\begin{equation}\label{eq:conv-size}
  |\rho s|\le Y:=4M^2N^{2/d}\qquad\text{for every }\rho .
\end{equation}
If $\mathfrak p$ is inert and $\mathfrak P=\mathfrak p\mathcal O_K$, then $N_{K/F}\mathfrak P=\mathfrak p^2$, so
$v_{\mathfrak p}(s)=2v_{\mathfrak P}(v)$ is even. Therefore $D(S)\le|\mathcal S(Y)|$, where
\[
  \mathcal S(Y)=\{s\in\mathcal O_F\setminus\{0\}:\ |\rho s|\le Y\ \forall\rho,\ v_{\mathfrak p}(s)\ \text{even for every inert }\mathfrak p\}.
\]
Note $Y^m=(4M^2)^mN$. Theorem~\ref{thm:converse} follows from Proposition~\ref{prop:conv-count} below with $Z=Y^m$, together with
the elementary count $|\mathcal B_K(N,M)|\asymp_{K,M}N$. The upper bound is the analogue of Lemma~\ref{lem:B-count} for $K$. For
the lower bound fix an integral basis $\omega_1,\dots,\omega_d$ of $\mathcal O_K$ and put $c=1/\max_\sigma\sum_i|\sigma\omega_i|$; every
$\sum_ia_i\omega_i$ with $a_i\in\mathbb Z$, $|a_i|\le cN^{1/d}$ lies in $\mathcal B_K(N,M)$, and there are $\gg N$ of them.

\subsection{Counting restricted ideals}
Let $a$ be the indicator function of the integral ideals $\mathfrak s$ of $\mathcal O_F$ such that $v_{\mathfrak p}(\mathfrak s)$ is even for
every inert $\mathfrak p$. It is multiplicative, and $a(\mathfrak p^k)\le1$.

\begin{lemma}[Mertens for the allowed primes]\label{lem:conv-mertens}
$\sum_{N\mathfrak s\le x}a(\mathfrak s)/N\mathfrak s\ll_K(\log x)^{1/2}$ for $x\ge2$.
\end{lemma}
\begin{proof}
By multiplicativity the sum is at most
$\prod_{N\mathfrak p\le x}\sum_{k\ge0}a(\mathfrak p^k)N\mathfrak p^{-k}$. Inert primes contribute
$\prod(1-N\mathfrak p^{-2})^{-1}\ll1$, and the finitely many ramified primes contribute $O(1)$. The split primes contribute
$\exp\bigl(\sum_{\mathfrak p\ \mathrm{split},\,N\mathfrak p\le x}N\mathfrak p^{-1}+O(1)\bigr)$. Mertens' theorem for number fields
\cite[Theorem~1]{garcialee} (classical Mertens when the field is $\mathbb Q$) gives $\sum_{N\mathfrak P\le x}N\mathfrak P^{-1}=\log\log x+O_K(1)$ over primes $\mathfrak P$ of $K$, and the same for $F$.
Each split $\mathfrak p$ gives two primes of $K$ of norm $N\mathfrak p$, each inert $\mathfrak p$ one prime of norm $N\mathfrak p^2$, and
each ramified $\mathfrak p$ one prime of norm $N\mathfrak p$. Hence
$\sum_{\mathfrak p\ \mathrm{split},\,N\mathfrak p\le x}N\mathfrak p^{-1}=\tfrac12\log\log x+O_K(1)$, and the lemma follows.
\end{proof}

\begin{lemma}[A Halberstam--Richert inequality]\label{lem:conv-HR}
For $x\ge2$ let $A(x)=\sum_{N\mathfrak s\le x}a(\mathfrak s)$. Then
\[
  A(x)\ll_K\frac{x}{\sqrt{\log x}} .
\]
\end{lemma}
\begin{proof}
For a prime power put $w(\mathfrak p^k)=k\log N\mathfrak p$. Then $\log N\mathfrak s=\sum_{\mathfrak q\parallel\mathfrak s}w(\mathfrak q)$, the sum over
the prime powers $\mathfrak q=\mathfrak p^k$ with $\mathfrak p^k\parallel\mathfrak s$ (exactly dividing). For each such $\mathfrak q$ factor $\mathfrak s=\mathfrak q\mathfrak s'$ with $\mathfrak p\nmid\mathfrak s'$. Then
$a(\mathfrak s)=a(\mathfrak q)a(\mathfrak s')\le a(\mathfrak s')$, and
\[
  \sum_{N\mathfrak s\le x}a(\mathfrak s)\log N\mathfrak s\le\sum_{N\mathfrak s'\le x}a(\mathfrak s')\sum_{N\mathfrak q\le x/N\mathfrak s'}w(\mathfrak q)
  \ll_K x\sum_{N\mathfrak s'\le x}\frac{a(\mathfrak s')}{N\mathfrak s'},
\]
where now $\mathfrak q$ runs over all prime powers. Here $\sum_{N\mathfrak q\le y}w(\mathfrak q)\ll_Fy$: the terms with $k=1$ are
$\ll_Fy$ by Landau's prime ideal theorem, and those with $k\ge2$ contribute $\ll_F\sum_{2\le k\le\log_2y}k\,y^{1/k}\ll\sqrt y(\log y)^2$. Since $\log x=\log N\mathfrak s+\log(x/N\mathfrak s)$ and
$\log(x/N\mathfrak s)\le x/N\mathfrak s$,
\[
  A(x)\log x\ll_K x\sum_{N\mathfrak s\le x}\frac{a(\mathfrak s)}{N\mathfrak s}\ll_K x(\log x)^{1/2}
\]
by Lemma~\ref{lem:conv-mertens}.
\end{proof}

\begin{proposition}\label{prop:conv-count}
$|\mathcal S(Y)|\ll_K Z/\sqrt{\log Z}$ for $Z=Y^m\ge2$.
\end{proposition}
\begin{proof}
Each $s\in\mathcal S(Y)$ generates a principal integral ideal $\mathfrak s=(s)$ with $a(\mathfrak s)=1$ and $N\mathfrak s=|N_{F/\mathbb Q}s|\le Z$.
Fix such an ideal and one generator $s_0$. The other generators are $\eta s_0$ with $\eta$ a unit, and $|\rho(\eta s_0)|\le Y$ for all
$\rho$ means that the logarithmic vector $(\log|\rho\eta|)_\rho$ lies in the set
$\{x:\ x_\rho\le\log Y-\log|\rho s_0|\}$ intersected with the hyperplane $\sum e_\rho x_\rho=0$. This is a simplex of diameter
$\ll1+\log(Z/N\mathfrak s)$, so by Dirichlet's theorem it contains $\ll_F(1+\log(Z/N\mathfrak s))^{r-1}$ unit vectors, where $r$ is
the number of $\rho$; each vector comes from at most two units, $\pm\eta$, since $F\subset\mathbb R$. Hence
\[
  |\mathcal S(Y)|\ll\sum_{N\mathfrak s\le Z}a(\mathfrak s)\Bigl(1+\log\frac{Z}{N\mathfrak s}\Bigr)^{r-1}
  =\int_{1^-}^{Z}\Bigl(1+\log\frac Zt\Bigr)^{r-1}dA(t).
\]
Integrating by parts, this is $A(Z)+(r-1)\int_1^Z A(t)(1+\log(Z/t))^{r-2}\,dt/t$. Split the integral at $t=\sqrt Z$. The
part $t\le\sqrt Z$ is $\ll\sqrt Z(\log Z)^{r}$ by $A(t)\ll t$. For $t>\sqrt Z$ Lemma~\ref{lem:conv-HR} gives
$A(t)/t\ll(\log Z)^{-1/2}$, and $\int_1^Z(1+\log(Z/t))^{r-2}dt\ll Z$. Both parts are $\ll Z/\sqrt{\log Z}$.
\end{proof}

\subsection{Examples}
\begin{example}[A near-optimal set far from every lattice]\label{ex:zeta5}
Let $K=\mathbb Q(\zeta_5)$, embedded with $\zeta_5=e^{2\pi i/5}$; it is conjugation-stable of degree $4$ and $F=\mathbb Q(\sqrt5)$.
For large $N$ the set $\mathcal B=\mathcal B_K(N,1)$ has $\asymp N$ points and, by Theorem~\ref{thm:converse}, $O(N/\sqrt{\log N})$ distinct
distances. Multiplication by $\zeta_5$ maps $\mathcal B$ to itself. In the integral basis $1,\zeta_5,\zeta_5^2,\zeta_5^3$ of $\mathcal O_K$ the
coordinates of $x$ are fixed linear combinations of the four conjugates $\sigma x$, so for $x\in\mathcal B$ they are integers of size
$O(N^{1/4})$. Consequently:
\begin{enumerate}
\item[(a)] every affine $\mathbb Q$-subspace $V\subseteq K$ of dimension $k$ meets $\mathcal B$ in $O(N^{k/4})$ points, uniformly in $V$:
  some $k$ of the coordinates restrict to an injective map on $V$;
\item[(b)] for every subgroup $\Gamma\subset\mathbb C$ of rank at most two (in particular every planar lattice) and every
  $t\in\mathbb C$, $|\mathcal B\cap(t+\Gamma)|=O(\sqrt N)$. Indeed, for a fixed $x_0\in\mathcal B\cap(t+\Gamma)$ the differences
  $x-x_0$ lie in $\Gamma\cap K$, whose $\mathbb Q$-span has dimension at most two, so (a) applies with $k=2$;
\item[(c)] every line $\ell$ meets $\mathcal B$ in $O(\sqrt N)$ points. Indeed, if $x\neq y$ lie in $\mathcal B\cap\ell$, then every
  $z\in\mathcal B\cap\ell$ has $(z-x)/(y-x)\in K\cap\mathbb R=F$, so $\mathcal B\cap\ell\subseteq x+F(y-x)$, and (a) applies with $k=2$.
\end{enumerate}
By (b), $\mathcal B$ is not a union of fewer than $c\sqrt N$ translated pieces of planar lattices. In particular, if being ``obtained from the sets $L_r$''~\cite[\S2]{sheffer} is read as allowing similarities, subsets and
bounded unions (our reading; the survey does not specify the operations), then $\mathcal B$ is not obtained in this way.
\end{example}

\begin{remark}\label{rem:sharp-line}
The argument of (c) applies to every box: for $x\neq y$ in $\mathcal B_K(N,M)$ the line through them meets the box inside
$x+F(y-x)$, an affine $\mathbb Q$-subspace of dimension $d/2$ whose points have integral coordinates of size $O_{K,M}(N^{1/d})$.
Hence every line contains $O_{K,M}(\sqrt N)$ points of $\mathcal B_K(N,M)$. So for $P=\mathcal B_K(N,M)$, or any subset of it with
$n\gg N$ points, the bound $c\sqrt n$ of Theorem~\ref{thm:A} is sharp up to the constant.
\end{remark}

\begin{example}[Exceptional points are necessary]\label{ex:outlier}
Fix $\alpha,\beta>0$ with $\alpha+\beta<\log 2-1/2$. There are near-optimal sets $P$ of arbitrarily large
size $n$ with the following property. Fix $c>0$ and $M\ge1$. For all sufficiently large members of the sequence,
if a direct similarity $\phi$ sends at least $cn$ points into $\mathcal B_K(n,M)$ for any nonreal
conjugation-stable number field $K$, then $K=\mathbb Q(i)$ and at least
$(1-o(1))\sqrt{\log\log n}$ points $z\in P$ satisfy both
\[
  |\phi(z)|\gg_{c,M}\sqrt n\,(\log n)^\alpha,\qquad
  \min\{q\in\mathbb Z_{>0}:q\phi(z)\in\mathbb Z[i]\}\gg_{c,M}(\log n)^\beta .
\]
Thus even a bounded number of exceptions would not suffice in Theorem~\ref{thm:C}.
\end{example}
\begin{proof}
For a large integer $N$ put $\ell=\log N$, $w=\log\ell$, $h=\lfloor\sqrt{\log\log N}\rfloor$,
$j_0=\lceil\ell^\alpha\rceil$, and take a power of two $b\asymp\ell^\beta$.
Start with the grid $G=\{0,\ldots,N-1\}+i\{0,\ldots,N-1\}$ and the $h$ points $z_j=jN+1/b$
for $j_0\le j<j_0+h$. We delete $o(N^2)$ points of $G$.

Choose $0<\delta<1$ with $(1-\delta)\log 2>1/2+\alpha+\beta$.
For uniform $x\in G$ let $X_j(x)$ count the distinct primes $p\le N^{1/10}$, $p\equiv1\bmod4$,
dividing $s_j(x)=|b(x-z_j)|^2$. Modulo such a prime the zero set is a union of two distinct
intersecting lines, since $b$ is invertible and $-1$ is a square. Thus the probability is
$u_p+O(1/N)$ with $u_p=(2p-1)/p^2$. For distinct $p,p'$ the joint probability is
$u_pu_{p'}+O(1/N)$ by the Chinese remainder theorem. Indeed for modulus $a=p$ or $pp'$ there
are $O(a)$ residue pairs to count, each contributing $(N/a)^2+O(N/a)$ grid points.
The split-prime reciprocal sum for $\mathbb Q(i)/\mathbb Q$ gives
$\mathbb E X_j=w+O(1)$, and summing the variances and covariances gives
$\operatorname{Var}X_j\ll w+N^{1/5}/N$. Delete $x$ if any $X_j(x)<(1-\delta)w$.
Chebyshev's inequality and the union bound remove $O_\delta(hN^2/w)=o(N^2)$ points.

Every remaining value $s=s_j(x)$ has at least $2^{(1-\delta)w}$ representations
$s=u^2+v^2$ in integers. Indeed, in the Gaussian factorization each split prime dividing $s$
allows its full exponent to be placed on either prime above it in $u+iv$, independently.
All these representations satisfy
\[
  \bigl|\sqrt{u^2+v^2}-bjN\bigr|\le 3bN,\qquad u^2+v^2\equiv1\pmod b .
\]
There are $O(b)$ residue pairs modulo $b$ satisfying the congruence. Choose the even coordinate
first. The odd coordinate has at most four choices. Indeed, if $r,t$ are odd and
$b\mid(r-t)(r+t)$, exactly one of $r-t,r+t$ is $2$ modulo $4$ and the other is
divisible by $b/2$. Thus $r\equiv\pm t\bmod (b/2)$.
In each residue class the annulus contains $O(j_0 N^2)$ points, by placing disjoint squares of
side $b$ at them and enlarging the annulus by $2b$. Its enlarged area is $O(b^2j_0 N^2)$,
since $h=o(j_0)$. Distinct values of $s$ have disjoint representations.
Thus all the $z_j$ together give at most
\[
  O\bigl(hbj_0 N^2\,2^{-(1-\delta)w}+h^2\bigr)=o(N^2/\sqrt{\ell})
\]
distances involving an added point. The remaining grid distances are $O(N^2/\sqrt{\ell})$
by Theorem~\ref{thm:converse} applied to $\mathcal B_{\mathbb Q(i)}(N^2,2)$.
Thus $n\sim N^2$ and $P$ is near-optimal.

Write $\phi(x)=a x+t$. Among the grid points sent into the box there is a row with $\gg_c N$ points
and also a column with $\gg_c N$ points. Horizontal and vertical differences give $a,ia\in K$.
On the row one gap $k$ satisfies $1\le k\ll_c1$, so $ka$ is a nonzero algebraic integer.
The full span of the row is $\gg_c N$, whence $|\sigma a|\ll_{c,M} n^{1/d}/N$ for every embedding.
Since $i\in K$, the degree $d$ is even. If $d\ge4$, every conjugate of $ka$ has modulus
$O_{c,M}(n^{1/4}/N)=O_{c,M}(N^{-1/2})<1$ uniformly in $d$ for large $N$.
This contradicts $|N_{K/\mathbb Q}(ka)|\ge1$. Thus $K=\mathbb Q(i)$, $|a|\asymp_{c,M}1$,
and $t\in\mathbb Q(i)$ with $|t|\ll_{c,M}N$. Consequently $|\phi(z_j)|\gg_{c,M}j_0 N$.
If $q\phi(z_j)\in\mathbb Z[i]$, choose a grid point $x$ sent into the box. Then
$qka(z_j-x)\in\mathbb Z[i]$. Since $ka\in\mathbb Z[i]$ and $z_j-x-1/b\in\mathbb Z[i]$,
we have $qka/b\in\mathbb Z[i]\setminus\{0\}$ and $q\gg_{c,M} b$.
This holds for all $h$ added points, with $h\sim\sqrt{\log\log n}$ since $n\sim N^2$.
\end{proof}

\appendix
\section{Uses of the distance hypothesis in Price's proof}\label{app:Dsites}
Parts I and II rerun the argument of~\cite{price} under the fixed bound $\mathbf H(C)$ in place of $D(P)\sqrt L/n\to0$. The two
tables below list every place where that argument uses an upper bound for $D(P)$, by section, proposition and equation number
of~\cite{price}. Each row gives the original use, the estimate that replaces it under $\mathbf H(C)$, and the threshold on $n$, $T$ or
$R$ that makes the replacement valid. All other inputs from~\cite{price} are used with unchanged hypotheses; they are listed after
each table.

{\small
\providecommand{\dsr}{\raggedright\let\\\tabularnewline\hspace{0pt}}
\renewcommand{\arraystretch}{1.2}
\begin{longtable}{@{}p{2.3cm}p{4.3cm}p{4.6cm}p{3.3cm}@{}}
\caption{Uses of the distance hypothesis in \cite[\S\S1--25]{price}. Here \(\mathbf H(C)\) is
\(D(P)\le Cn/\sqrt L\) with fixed \(C\ge1\). The thresholds supplement the
large-\(n\) hypotheses of Part I. Here \(A\) is a sufficiently large absolute
constant, and \(A_1,A_2\) depend on the fixed counting constants of
Proposition~\ref{prop:fixed22}.}\label{tab:Dsites-AB}\\
\hline
Price location & Original use & Replacement under \(\mathbf H(C)\) & Threshold\\
\hline
\endfirsthead
\hline
Price location & Original use & Replacement under \(\mathbf H(C)\) & Threshold\\
\hline
\endhead
\hline
\endfoot
\dsr \S1.1, \S2.2, (2.4)--(2.5) & \dsr The length count gives \(\ge M^2/D(P)\) comparisons on \(M=bn^2\) segments. The probability estimate uses \(D(P)\le n/\sqrt L\). & \dsr Count \(\ge b^2n^3\sqrt L/C\). For \(N\) comparisons the mass is \(\le2(CN/(n^3\sqrt L))^{1/2}\). Conditioning on mass \(\ge1/2\) permits \(2W\) in (2.4) (Lemma~\ref{lem:ab-comparison}). & \dsr \(16C\le L^{3/2}\)\\
\dsr \S2.5, Lemma~2.1 and the paragraph after it & \dsr a proper affine subfield-line holds \(\le2D(P)\) points; nonreal field from \(n-1>D(P)\) & \dsr line loss \(O(n^2/J+nD(P))\); surviving comparisons \(\gg n^3\sqrt L/C\) against \(O(n^3L^{0.2})\); nonreal since \(n-1>Cn/\sqrt L\) (Lemma~\ref{lem:ab-field}) & \dsr \(L^{0.3}\ge AC\), \(n\) large\\
\dsr \S5.3, (5.6)--(5.7) & \dsr Loss \(\ll a_0+v\) with \(v^2=(1+N/n^3)/\sqrt L\) & \dsr Loss \(\ll a_0+\sqrt C\,v\). For total excluded probability \(p\), loss \(\ll (p+\sqrt C L^{-1/4})^{1/2}\). & \dsr none\\
\dsr \S\S6.1--6.2 & \dsr Bad segments and mass tests at a fixed level & \dsr List loss \(O(n^2\sqrt{CW}L^{-1/4})\). Ends add \(O(n^2\sqrt C L^{-0.175})\). & \dsr \(CW\le L^{0.2}\), \(C\le L^{0.05}\) suffice for loss \(O(n^2L^{-0.15})\)\\
\dsr \S6.4 & \dsr Centre and disc tests against \(O(n^3L^{0.15})\) & \dsr Lower counts \(n^3L^{0.22}/C\) and \(\gg n^3\sqrt L/C\) (Lemma~\ref{lem:ab-affine}) & \dsr \(L^{0.07}\ge AC\)\\
\dsr \S7, Prop.~7.1 & \dsr comparison lower bounds in the row and induction tests & \dsr lower powers \(0.44,0.38,0.38\) of \(L\), divided by \(C\), against losses of power \(\le0.16\); excluded motion probability \(O_C(L^{-0.17})\) (Lemma~\ref{lem:ab-affine}) & \dsr \(L^{0.22}\ge AC\), \(C\le L^{0.04}\) for the grid loss in \S7.1\\
\dsr \S\S8.1, 8.4--8.5, 8.7; Assertion~A & \dsr witness masses \(L^{-0.006}\), \(L^{-0.002}\) against the losses; contraction bin; entropy parameter \(A=2W\) & \dsr first loss \(O_C(L^{-0.01})\), later \(O_C(L^{-0.0025}+L^{-1/4})\); \(\gg n^3\sqrt L/C\) comparisons before binning; parameter \(\le W/2+\log C+O(1)\le2W\); degree cap \(100W^2\) unchanged (Proposition~\ref{prop:fixedA}) & \dsr \(n\ge n_A(C)\)\\
\dsr \S10, Prop.~10.1, Lemma~10.2 & \dsr real-line cap \(D(P)+1\); sparse-grid hypothesis on subsets; final union bound; \S10.2 initial scales; \S10.5 exclusions and median deletion; \S10.9 reference choice & \dsr cap \(1+Cn/\sqrt L\) with the reference \(n\); rich-line discard \(O(n^2L^{-0.1}+Cn^2L^{-1/2}+n)\); \(n^3\sqrt L/(CW^{20})\) against \(O(n^3L^{0.1})\) and \(O(n^3W^{200000})\); \(\gg n^3\sqrt L/C\) comparisons before angle binning (\S10.2); exclusions cost \(O(\sqrt C\,n^2L^{-0.2})\) segments and the median loss is \(O_C(nW^5L^{-0.1})\) (\S10.5); reference choice \(O_C(n^2L^{-0.2})\) (\S10.9) (Lemma~\ref{lem:ab-spread}) & \dsr \(L^{0.4}\ge ACW^{20}\), \(W^{200000}\le L^{0.1}\)\\
\dsr \S11.1; \S\S13, 15--17 & \dsr comparison premise in the unrestricted range \(S=L\); stopping test & \dsr \(n^3L^{0.46}/C>n^3L^{0.40}\); stopping test \(n^3L^{0.42}/C\) against \(O(n^3L^{0.10})\); reference loss \(O_C(n^2L^{-0.2})\) per group (Lemma~\ref{lem:ab-residues}) & \dsr \(L^{0.06}\ge AC\)\\
\dsr \S18, Prop.~18.1 & \dsr level-list bound in the simultaneous step & \dsr \(\rho^2\sqrt L\ll_A CW\) for the prime cutoff exponent \(A\) of \S18.1. Sum over \(D(P)\le n\) lengths in \S18.2 (Lemma~\ref{lem:ab-residues}) & \dsr \(CW=o(\sqrt L)\)\\
\dsr Prop.~21.1, \S\S21.2--21.5 & \dsr hypothesis \(D(P)=o(n/\sqrt L)\); bad-segment bound & \dsr \((B_0/n^2)^2\ll C(1+L^{3\tau})L^{-1/2}=o(1)\); relabelled constant \(2C\) (Lemma~\ref{lem:ab-heights}) & \dsr \(C=o(L^{1/2-3\tau})\), \(3\tau<1/2\)\\
\dsr Prop.~22.1: \S22.1 hypotheses; \S22.6 & \dsr hypothesis \(D(P)\le n/\sqrt L\); \(\le D(P)R^{0.04}\) colours; colour Cauchy--Schwarz; reuse of the saving for the loss \(O(nR^{-0.03})\) & \dsr colour count unchanged (relative to \(D(P)\)); \(M/(\omega n^2)\le\sqrt{A_2C}\,R^{-0.075}\le R^{-0.04}\), also \(\le c_{\rm ret}/2\) (Proposition~\ref{prop:fixed22}) & \dsr \(R\ge(A_1C)^{15}\)\\
\dsr \S25 (start), \S25.3, \S\S25.5--25.6; Assertion~B & \dsr relabelled hypothesis and noncollinearity (start of \S25); large discriminant: colours are lengths (\S25.3); marking in the small-discriminant case; colour inequality & \dsr coefficient \(\le2C\) after relabelling; nonreal since \(n-1>2Cn/\sqrt L\); colours \(\le D(P)\le D(P)R^{0.04}\) with \(\omega=1\) (\S25.3); marked segments \(O(\sqrt C\,n^2L^{-0.249})\); H\"older adds a factor \(C^{O(t)}\) to the relative error for a fixed small \(t\); at least \(\omega n^2/2\) segments remain. First-range factor \(1+o(1)\) gives \(c_B=1/5\) (Proposition~\ref{prop:fixedB}) & \dsr \(0<\delta<0.01\), \(L^{\delta/100}\ge (2A_1C)^{15}\) for relabelled \(L\), and \(n\) large in \(C,\delta\)\\
\dsr \S1.2, final contradiction & \dsr Assertion~D against \(\varepsilon\to0\) & \dsr not used: the improvement is iterated to a bounded parameter and stopped (Proposition~\ref{prop:iter}) & \dsr \(T_*(C)\) of Proposition~\ref{prop:iter} with \(C_{\rm it}=10C\)\\
\end{longtable}
}
We use Propositions 3.1, 4.1, 9.2, 11.1, 12.1, 13.1 and 17.1 of
\cite{price} with unchanged hypotheses, supplying the unrestricted comparison
premise of \S11.1 where needed. The same applies to Lemmas 3.2, 9.1, 14.1,
19.1, 20.1, 23.1--23.3 and 24.1.

{\small
\providecommand{\dsr}{\raggedright\let\\\tabularnewline\hspace{0pt}}
\renewcommand{\arraystretch}{1.2}
\begin{longtable}{@{}p{2.3cm}p{4.3cm}p{4.6cm}p{3.3cm}@{}}
\caption{Uses of the distance hypothesis in \cite[\S\S26--32]{price}. Here \(\mathbf H(C)\) is
\(D(P)\le Cn/\sqrt L\) with \(C\ge1\). Constants \(A_i\) are absolute.}\label{tab:Dsites-CD}\\
\hline
Price location & Original use & Replacement under \(\mathbf H(C)\) & Threshold\\
\hline
\endfirsthead
\hline
Price location & Original use & Replacement under \(\mathbf H(C)\) & Threshold\\
\hline
\endhead
\hline
\endfoot
\dsr \S26  & \dsr none & \dsr \S26 is used unchanged & \dsr none\\
\dsr Prop.~27.1, start of proof  & \dsr reduction to \(D(P)\le n/\sqrt L\) (else the proposition is immediate) & \dsr not made: (27.1) is proved directly for every \(D(P)\) (Lemma~\ref{lem:term}) & \dsr none\\
\dsr \S\S27.2--27.3  & \dsr colors: \(\le D(P)2^{2/\theta}\); Cauchy--Schwarz gives \(\ge c\,\omega^2n^4/D(P)\) comparisons & \dsr unchanged; both are valid for every \(D(P)\) & \dsr none\\
\dsr end of \S27.3; (27.2)  & \dsr (27.1) \(D(P)\ge A_3^{-1}n\omega T^{-116}\) with \(D(P)\le n/\sqrt L\) gives \(\omega\le T^{170}/\sqrt L\) & \dsr \(\omega\le A_3C\,T^{116}/\sqrt L\le T^{170}/\sqrt L\); the bounds on \(\mu\) follow as before (Lemma~\ref{lem:term}) & \dsr \(T\ge T_1(C)=(A_3C)^{1/54}\)\\
\dsr Assertion D  & \dsr \(D(P)\ge(n/\sqrt L)e^{-T^{110}}\), deduced from (27.1) & \dsr unchanged; no upper bound on \(D(P)\) is used & \dsr none\\
\dsr Prop.~28.1, hypothesis; (28.2)  & \dsr \(D(P)\le n/\sqrt L\); \(\mu_*\ge\log L-1300\log T\) via (27.2) & \dsr \(\mathbf H(C)\); (27.2) from Lemma~\ref{lem:term}, loss \(341+900<1300\) (Lemma~\ref{lem:rect}(a)) & \dsr \(T\ge T_1(C)\)\\
\dsr Prop.~28.1, start of proof  & \dsr a real box field gives \(n-1>n/\sqrt L\) distances & \dsr \(n-1>Cn/\sqrt L\) (Lemma~\ref{lem:rect}(a\('\))) & \dsr \(L\ge C^4\), \(n\) large\\
\dsr \S28.1, line cutoff  & \dsr a line holds \(\le D(P)+1\le n/\sqrt L+1\) points; pairs on lines with \(>L^{0.17}\) points: \(O(n^2L^{-0.17})\) & \dsr \(\le Cn/\sqrt L+1\) points per line; \(\le2A_6n^2L^{-0.17}\) pairs (Lemma~\ref{lem:rect}(b)) & \dsr \(L^{0.33}\ge C\)\\
\dsr \S28.7, final Cauchy--Schwarz  & \dsr over lengths, with \(D(P)\le n/\sqrt L\) & \dsr extra factor \(C\): \(\rho^2\le A_7C\sqrt L\,e^{-\mu_*/2}(\eta^{1/5}+e^{-T^3}+L^{-0.015})\) (Lemma~\ref{lem:rect}(c)) & \dsr \(T\ge(A_4C)^{1/99000}\), \(A_4\ge4A_7\)\\
\dsr \S29.1  & \dsr whole-square comparison count from Prop.~28.1 & \dsr supplied by Lemma~\ref{lem:rect} (Lemma~\ref{lem:deg}) & \dsr \(T\ge T_2(C)\)\\
\dsr Prop.~30.1 (proof)  & \dsr rectangle bound of \S28 & \dsr supplied by Lemma~\ref{lem:rect} (Lemma~\ref{lem:diff}) & \dsr \(T\ge T_2(C)\)\\
\dsr \S30.3  & \dsr \(|\mathcal D|\le D(P)e^{T^{\xi/10}}\le n\omega e^{T^{\xi/10}}\), using \(\omega\gg T^{50}/\sqrt L\) from (26.6) & \dsr \(D(P)\le Cn/\sqrt L\le A_8C\,T^{-50}n\omega\le n\omega\) (Lemma~\ref{lem:diff}) & \dsr \(T^{50}\ge A_8C\)\\
\dsr start of \S31, relabelling  & \dsr after deleting \(O(n/(\log T)^{12})\) points, \(D(P')\le n'/\sqrt{L'}\) (the slack \(1/2\) in Assertion~C) & \dsr \(n'\ge n/2\), \(L'\le L\), so \(\mathbf H(2C)\) holds for \(P'\) (Prop.~\ref{prop:C}, item 2) & \dsr none\\
\dsr start of \S31, \S27 afresh  & \dsr Prop.~27.1 and (27.2) on \(P'\) at \(T=2T_{\rm old}\) & \dsr Lemma~\ref{lem:term} at constant \(2C\) & \dsr \(T\ge T_1(2C)\)\\
\dsr start of \S32; \S32.4  & \dsr \(O(D(P))\), then \(\le D(P)R^{0.04}\) colors (length and large-norm allocations) & \dsr same count for \(P'\); it is relative to \(D(P')\) & \dsr none\\
\dsr \S32.4, rotation model  & \dsr Prop.~22.1 with \(D(P)\le n/\sqrt L\) & \dsr Prop.~\ref{prop:fixed22} at constant \(2C\); the output field is a conjugation-stable subfield of \(K\) & \dsr \(R=(2T_{\rm old})^{10^{-4}}\ge(2A_1C)^{15}\)\\
\dsr Assertion C, overall  & \dsr threshold on \(T\) absolute & \dsr all rows above hold for \(T_{\rm old}\ge T_3(C)=(A_9C)^{10^9}\) (Prop.~\ref{prop:C}) & \dsr \(T_{\rm old}\ge T_3(C)\)\\
\end{longtable}
}
The following results of \cite{price} are used as black boxes with unchanged hypotheses, since they involve no
upper bound on \(D(P)\):
\begin{itemize}
\item the sieve in a box, \S26, including (26.6);
\item the upper bound \(O(\omega n^3T^{116})\) and the exclusions of \S\S27.1--27.3;
\item \S\S28.2--28.6;
\item the lattice and grid-entropy inputs of \S29.2;
\item \S\S30.1--30.2;
\item \S\S31.1--31.3;
\item the discarding criterion and the two-sided passing estimates of \S\S32.1--32.3;
\item the number-field estimates of \S23, including (23.1);
\item Propositions 9.2, 15.1 and 17.1, and \S11 under the rectangle hypothesis of \S11.1, in the box range.
\end{itemize}
Proposition 22.1 is not used as a black box. It is replaced by Proposition~\ref{prop:fixed22}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}